\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{pairblue}{HTML}{006BA4}
\definecolor{pairfill}{HTML}{DCEBF5}
\definecolor{cdwamber}{HTML}{B8560C}
\definecolor{cdwfill}{HTML}{FDECE0}
\definecolor{accentplum}{HTML}{5B3A82}
\definecolor{plumfill}{HTML}{EEE7F5}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Direct First-Order Transition from Charge-Density-Wave Order to Pairing\\[0.14em]
  in Finite-Frequency Hubbard--Holstein Models on Decorated Lattices}
\newcommand{\pdfpapertitle}{Direct First-Order Transition from Charge-Density-Wave Order to Pairing in Finite-Frequency Hubbard-Holstein Models on Decorated Lattices}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 29, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Direct first-order transition between checkerboard charge-density-wave order and pairing order in two- and three-dimensional finite-frequency Hubbard-Holstein models},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{hhthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{hhrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{hhthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{hhrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.34\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{6.0mm}%
    \setlength{\rightmargin}{6.0mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.04}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.24\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.6pt}{16.6pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
In the finite-frequency Hubbard--Holstein model at unit on-site repulsion, phonon frequency, and electron--phonon coupling, phonon retardation gives the second-order pseudospin interaction an easy-axis anisotropy of \(\ee^2\): virtual hopping transfers on-site singlet pairs between neighboring sites while generating a strictly stronger diagonal charge repulsion, pitting checkerboard charge-density-wave (CDW) order near half filling against doped pairing. Can a microscopic electron--phonon Hamiltonian with repulsive on-site electron interactions and untruncated quantum oscillators undergo a direct first-order transition between these phases, without an intervening phase interval, intersite Coulomb repulsion, or applied magnetic flux, despite the continuous \(U(1)\) phase fluctuations of the doped state? Here we prove that it does in two and three dimensions on a family of periodic decorated Euclidean lattices with \(2m\)-site complete bipartite unit cells and uniform positive hopping \(t\) on every bond. Fixing in order a sufficiently large dimensionless ratio \(\beta m t^2\) (temperatures well below the unit-cell pair-transfer scale), a sufficiently large finite integer \(m\), and a sufficiently small \(t > 0\) (fixing the inverse temperature \(\beta\)), we remove the oscillator cutoff on each finite torus before taking the thermodynamic limit through all integer periods, including odd lengths. Sweeping only the chemical potential measured relative to half filling drives a first-order jump of at least \(0.799\) electrons per site at a nondifferentiable pressure corner at positive chemical potential. Over an explicit unsaturated interval starting at half filling, this corner is the unique boundary between two incompatible regimes. For each fixed chemical potential in this interval, below the corner (including half filling) we obtain long-range cell-averaged staggered charge correlations, a nonvanishing mean-square staggered optical displacement, exponentially decaying bare on-site pair correlations, and vanishing winding and long-wavelength transverse stiffnesses; above the corner, those charge correlations decay exponentially, while winding stiffness and normalized zero-field curvature for every nonzero static transverse field on the cell lattice stay bounded below by a fixed positive multiple of \(m t^2\) on all sufficiently large tori. With the finite unit cell fixed before the thermodynamic limit, the uniform static susceptibility of bare on-site pairs remains bounded on the checkerboard side and diverges on the pairing side. In three dimensions, bare on-site pairs exhibit off-diagonal long-range order with extensive susceptibility; in two dimensions, their correlations obey upper and lower power-law bounds at large separation and the susceptibility diverges subextensively. Uniformly over all chemical potentials in two dimensions, the largest eigenvalue of the bare on-site pair correlation matrix is subextensive, ruling out macroscopic condensation in any of its modes, consistent with the Mermin--Wagner--Hohenberg theorem. To control fermionic signs in the microscopic trace expansion, the proof combines an exact angular representation and cluster expansion around the single-cell variational crossing on even and odd periods, together in the pairing regime with a positive Gaussian integral representation of the cosine weight (with an angle-dependent correction) and scale-by-scale summation over defect signs. The complete proof has been formally verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The competition between charge-density-wave (CDW) order and \(s\)-wave superconducting pairing is a defining theme in correlated electron--phonon systems. In the Hubbard--Holstein model~\cite{holstein1959a,holstein1959b,hubbard1963}, spin-\(1/2\) electrons experience a repulsive on-site interaction \(U > 0\) and couple linearly with strength \(g\) to local dispersionless optical oscillators of frequency \(\omega > 0\). When \(2 g^2 / \omega > U\), a Lang--Firsov displacement~\cite{langfirsov1963} makes the effective static on-site interaction \(U_{\mathrm{eff}} = U - 2 g^2 / \omega\) attractive, binding electrons into local spin-singlet pairs (on-site bipolarons). Once single-electron hopping \(t > 0\) is turned on, however, retardation breaks the half-filled \(SU(2)\) pseudospin degeneracy of the attractive Hubbard model~\cite{yang1989,zhang1990}: virtual hopping through excited intermediate phonon states generates both coherent pair transfer with per-spin-order amplitude \(C_- t^2\) (total off-diagonal transfer \(-2 C_- t^2\)) and an intersite diagonal charge repulsion with strictly larger amplitude \(C_+ t^2\)~\cite{freericks1996,han2020}. At unit parameters \(U = g = \omega = 1\), the retardation anisotropy equals \(\Delta = C_+ / C_- = \ee^2 \approx 7.389\). At half filling on bipartite lattices, this diagonal repulsion favors a commensurate checkerboard CDW accompanied by a staggered lattice distortion, whereas doping away from half filling penalizes checkerboard ordering and favors phase-coherent pairing.

Turning this strong-coupling picture into a rigorous theorem on a finite-dimensional microscopic Hamiltonian encounters four severe obstacles. First, at a candidate first-order transition where two bulk free energies cross, any volume-proportional truncation error in a perturbative effective Hamiltonian can hide an intervening phase (such as a homogeneous supersolid); proving a \emph{direct} transition requires controlling the full signed microscopic thermal trace right up to the crossing at all volumes. Second, standard finite-ground-state formulations of quantum Pirogov--Sinai theory~\cite{pirogov1975,borgs1989,borgs1996,dff1996,dff1999} perturb classical models with finitely many gapped ground states, whereas physically the checkerboard phase meets a continuous \(U(1)\)-symmetric pairing phase characterized by continuous phase fluctuations (long-range order in three dimensions and BKT-type algebraic pairing correlations~\cite{berezinskii1971,berezinskii1972,kt1973,fs1981} in two dimensions). Third, in two dimensions any fixed additive error in a pair correlation swamps the decaying algebraic signal at large distance, and nonzero global winding sectors carry \(O(1)\) free energy independently of the system size. Fourth, the local phonon Hilbert space is infinite-dimensional, so every thermal average, Peierls phase curvature, unbounded oscillator displacement, and imaginary-time Kubo susceptibility must be constructed after removing the oscillator cutoff \(K \to \infty\) at each fixed finite volume prior to the thermodynamic limit \(L \to \infty\), while working with the physical \emph{undressed} electronic pair operator \(d_i = c_{i\downarrow} c_{i\uparrow}\) rather than a dressed bipolaron.

In this paper we resolve all four difficulties simultaneously in both two and three dimensions on a family of bipartite, vertex-transitive decorated Euclidean lattices \((\Z/L\Z)^d \times \Z_2 \times \Z_m\) (\(d \in \{2, 3\}\)) carrying a single uniform positive one-electron hopping \(t > 0\) on every bond, with \(U = g = \omega = 1\), zero intersite density interactions, zero external flux, and no auxiliary sites. Fixing a finite unit cell size \(m\), weak hopping \(t > 0\), and fixed positive temperature \(T = \beta^{-1} > 0\) before taking \(L \to \infty\) over all integer periods (including odd side lengths), we prove that sweeping only the chemical potential \(\mu\) drives a direct first-order transition at a pressure corner \(\mu_\ast\) that uniquely separates the two phases across the positive-field interval \([0, \lambda \bar{h}]\), jumping directly from a checkerboard CDW and lattice-displacement phase into a phase with strictly positive static pair stiffness, three-dimensional off-diagonal long-range order (ODLRO)~\cite{yang1962}, and two-dimensional algebraic BKT-type pairing with strictly vanishing condensate fraction.

\subsection{Relation to prior work}\label{subsec:intro-prior}

Rigorous studies of the Hubbard--Holstein and related electron--phonon models have addressed spin structure, charge order, and susceptibility constraints under complementary hypotheses. Extending Lieb's spin theorems~\cite{lieb1989}, Freericks and Lieb~\cite{freericks1995} proved that, for an even number of electrons on a finite lattice, a broad class of electron--phonon Hamiltonians with nonpositive on-site Hubbard interaction admits a spin-singlet ground state, and under additional connectivity and regularity hypotheses (including phonon-independent hopping) established uniqueness within the fixed-particle-number problem; their theorem does not cover repulsive bare \(U > 0\) or thermodynamic phase transitions. For the purely electronic Hubbard model, Kubo and Kishi~\cite{kubokishi1990} used finite-temperature spin-reflection positivity to establish uniform upper bounds on the spin susceptibility of the attractive model and on the charge and on-site pairing susceptibilities of the half-filled repulsive model on bipartite lattices, while Koma and Tasaki~\cite{komatasaki1992} proved power-law upper bounds on two-dimensional pairing and magnetic correlations ruling out finite-temperature condensation.

For the half-filled Hubbard--Holstein model, Miyao analyzed ground-state spin and uniqueness properties under positive-definite effective interactions~\cite{miyao2017,miyao2018}, proved low-temperature staggered charge order in \(d \ge 3\) for the extended model with strong nearest-neighbor repulsion \(V_{\mathrm{nn}}\) and electron--phonon coupling~\cite{miyao2016}, and subsequently applied Pirogov--Sinai theory to establish CDW stability in extended electron--phonon systems with positive intersite repulsion, weak hopping, and large phonon frequency~\cite{miyao2024}. For a half-filled spinless model with dispersive optical phonons and \(\pi\) flux per plaquette, Macris and Piguet~\cite{macrispiguet1999cdw} proved simultaneous staggered charge and displacement order at strong coupling (at zero temperature on the square lattice and at sufficiently low positive temperatures on the cubic lattice). In a companion paper~\cite[Theorem~2.2]{misaki2026}, we proved condensation of bare on-site pairs and positive twist stiffness at low positive temperatures in a three-dimensional half-filled Hubbard--Holstein model at \(U = g = \omega = 1\), using triangular intracell hopping to frustrate charge order together with intercell \(\pi\) flux. By contrast, the present bipartite lattices have dispersionless phonons, uniform positive hopping on every bond, zero intersite density interaction (\(V_{\mathrm{nn}} = 0\)), and zero external flux: at the same unit on-site couplings, half filling sustains checkerboard charge and displacement order, and varying \(\mu\) alone drives a direct first-order transition into pairing in both two and three dimensions.

In rigorous statistical mechanics, Datta, Fern\'andez, and Fr\"ohlich used quantum Pirogov--Sinai theory to establish stability of regular classical phase diagrams with finitely many periodic ground states under small quantum perturbations~\cite{dff1996} and constructed controlled effective Hamiltonians and low-temperature phase diagrams in strongly asymmetric tight-binding regimes~\cite{dff1999}, while Kennedy and Lieb~\cite{kennedylieb1986} proved crystalline order in the Falicov--Kimball model. Because our high-density phase carries continuous \(U(1)\) phase coherence (true long-range pair order in three dimensions and algebraic correlations in two dimensions), our interface analysis integrates over cell phases without fixing a boundary angle and controls the resulting continuous fluctuations via a positive Gaussian representation of the cosine weight and a multiscale sum over defect signs inspired by Fr\"ohlich and Spencer~\cite{fs1981}.

On the numerical side, two-dimensional quantum Monte Carlo studies have compared charge, spin, and pairing correlations~\cite{noack1991,berger1995}, documented the breakdown of Migdal--Eliashberg theory~\cite{esterlis2018}, and shown how phonon dispersion modifies the competition between pairing and charge order~\cite{costa2018}; at half filling on the square lattice, Costa et al.~\cite{costa2020} found enhanced nonlocal \(s\)-wave pairing correlations between the antiferromagnetic and charge-ordered regimes of the Hubbard--Holstein model. Upon hole doping the square-lattice Hubbard--Holstein CDW insulator, two ground-state variational Monte Carlo studies reported phase separation: Ohgoe and Imada~\cite{ohgoe2017} used a Maxwell construction to place the apparent coexistence of CDW and \(s\)-wave pairing inside a phase-separated region, while Karakuzu et al.~\cite{karakuzu2017} inferred phase separation from a minimum in the energy per hole. At positive temperature, Bradley, Batrouni, and Scalettar~\cite{bradley2021} reported evidence for a density jump near half filling in the two-dimensional Holstein model, and within dynamical mean-field theory on the infinite-coordination Bethe lattice Murakami et al.~\cite{murakami2014} found a direct first-order CDW-to-superconductivity transition at weak and strong coupling alongside an intervening supersolid at intermediate coupling. Those numerical studies examine undecorated square lattices or the infinite-coordination limit over broader coupling regimes, whereas our theorem treats finite-dimensional decorated Euclidean lattices with large finite unit cells; we make no identification between the two parameter regimes.

The distinction from the infinite-coordination limit matters even for a large complete-bipartite cell \(K_{m,m}\). Because \(m\) is fixed strictly \emph{before} taking \(L \to \infty\), the coordination number \(m + 2d\) stays finite and interactions extend only to neighboring cells. Unlike mean-field approximations that predict true long-range condensation even in two dimensions, our two-dimensional theorem proves that the condensate fraction vanishes uniformly across all chemical potentials and all spatial modes of the bare on-site pair correlation matrix, in agreement with the Mermin--Wagner--Hohenberg theorem~\cite{komatasaki1992,merminwagner1966,hohenberg1967}; yet throughout the pairing regime, bare pair correlations obey upper and lower power-law bounds at large separation, the static pair susceptibility diverges subextensively, and both winding and cell-lattice transverse stiffnesses remain strictly positive.

\subsection{Summary of main results}\label{subsec:intro-summary}

Working directly on the untruncated electron--phonon Fock space at \(U = g = \omega = 1\) and uniform hopping \(t > 0\) on every bond of the decorated lattice with site set \(\mathcal V_L = \Lambda_L \times \{A, B\} \times (\Z/m\Z)\) over the cell torus \(\Lambda_L = (\Z/L\Z)^d\) (\(d \in \{2, 3\}\)), with energy scale \(\lambda = m C_- t^2\) (\(C_- = \ee^{-2}(1 - \ee^{-2})/2\)), inverse temperature \(\beta = c/\lambda\), and chemical potential \(\mu = \lambda h\), our main results (Theorems~\ref{thm:foundations} and~\ref{thm:direct}) establish the following:
\begin{enumerate}
  \item \emph{Microscopic results on finite tori (Section~\ref{sec:model}).} For every \(d \ge 1\), \(m \ge 1\), and integer period \(L \ge 3\), the lattice fermionic operators satisfy exact canonical anticommutation relations and the local atomic Hamiltonian obeys the displaced-oscillator eigenvalue identity. Removing the oscillator cutoff \(K \to \infty\) at fixed volume yields entire even complex Peierls partition functions with real free-energy second derivative equal to the cutoff limit of finite-section curvatures for all \(\beta > 0\); spectral decomposition in the full Fock space independent of the choice of eigenbasis, exact half filling \(n_L(0) = 1\), strictly increasing finite-volume density \(n_L'(\mu) = \beta V \Var(Q/V) > 0\), and charge and pair correlation convergence for all \(\beta \ge 1\); and squared staggered displacement convergence for all \(\beta \ge 2\).
  \item \emph{Pressure corner with a large density jump (Sections~\ref{sec:cell}--\ref{sec:corner}).} For \(d \in \{2, 3\}\), every sufficiently large dimensionless scale \(c\), every tolerance \(\eta > 0\), every sufficiently large finite \(m\), and every sufficiently small \(t > 0\) (with \(\beta \ge 2\) fixed before varying \(\mu\)), the infinite-volume pressure \(P(\mu) = \lim_{L\to\infty} P_L(\mu)\) over all integer periods \(L \ge 3\) is even and convex with a nondifferentiable corner \(\mu_\ast = \lambda h_{\mathrm{tr}}\) (\(h_{\mathrm{tr}}\) within \(\eta\) of the single-cell crossing \(H \in (\sqrt{\Delta^2 - 1}, \sqrt{\Delta^2 - 1} + 4/c)\)). Across \(\mu_\ast\), the electron density per site jumps from \(a \in [1, 1.001)\) to \(b \in (1.799, 1.901)\) by at least \(b - a \ge 799/1000\), approaching \(\sqrt{\Delta^2 - 1}/(\Delta + 1) \approx 0.873\) as \(c \to \infty\). On every nondegenerate compact subinterval \([p, q] \subset (a, b)\) (\(a < p < q < b\)), the finite-volume inverse functions \(n_L^{-1}\) converge uniformly to \(\mu_\ast\) while \(n_L'(\mu)\) attains arbitrarily large values at points with \(n_L(\mu) \in (p, q)\), and band saturation is uniformly excluded throughout \(h_{\mathrm{tr}} < h \le \bar{h} = \Delta - 1/32\) for all \(L \ge 3\).
  \item \emph{Checkerboard phase versus pairing phase at the same corner (Sections~\ref{sec:checkerboard}--\ref{sec:pairing}).} Along all integer side lengths \(L \ge 600\) (including odd periods), at each fixed \(h \in [0, h_{\mathrm{tr}})\) (including half filling \(h = 0\)) one eventually has staggered charge LRO (\(C_{xy} \ge 6/25\)), staggered oscillator displacement LRO (\(\langle \mathcal X^2 \rangle_L \ge 2/5\)), exponential decay of bare pair correlations (both cell-averaged and sitewise), and vanishing winding and long-wavelength transverse stiffness (with \(O(k^2 + \ee^{-L/32})\) decay on transverse cosine waves). Conversely, at each fixed \(h \in (h_{\mathrm{tr}}, \bar{h}]\), one eventually has exponential decay of staggered charge, positive winding and arbitrary static transverse stiffness at least \(\lambda/6\), and sitewise pair coherence across orbitals: in 3D, bare pairs eventually condense with ODLRO (\(G_{xy} \ge B/2\), \(\langle D^\dagger D \rangle_L \ge B/4\), macroscopic eigenvalue \(\ge V B / 4\), and sitewise \(M_{ij} \ge B/4\) for all \(r \ge r_0\) at each sufficiently large \(r_0\), where \(B = (\ee^{-2}/6)^2\)); in 2D, bare pair correlations eventually obey two-sided algebraic bounds between \((B/8)(1 + r)^{-1/1024}\) (for \(r \ge 10^4\), and sitewise \((B/16)(1 + r)^{-1/1024}\) for \(r \ge r_0\) at each sufficiently large \(r_0\)) and \(\ee^\nu (1 + r)^{-\nu}\) with \(\nu = (2 + 2048\beta t m)^{-1} > 0\), while the pair matrix satisfies \(0 \le M \le 32 V \ee^\nu (1 + L)^{-\nu} \mathbf{1}\) uniformly in all \(\mu\) and all \(L \ge 3\), ruling out condensation in every mode.
  \item \emph{Uniform static pair susceptibility (Section~\ref{sec:susceptibility}).} For the spatially uniform bare pair \(D = V^{-1}\sum_i d_i\), the static Kubo susceptibility \(\chi_L\) tracks \(\beta S_L = \beta V \langle D^\dagger D \rangle_L\) up to a volume- and cutoff-independent error for all \(L \ge 3\) and all \(\mu\). Consequently, \(\chi_L\) stays bounded throughout \([0, h_{\mathrm{tr}})\) and diverges throughout \((h_{\mathrm{tr}}, \bar{h}]\) with \(\chi_L / (\beta S_L) \to 1\), growing extensively (\(\chi_L \ge \beta V B / 8\) eventually) in 3D and subextensively (\(\chi_L / (\beta V) \to 0\) uniformly in \(\mu\)) in 2D. Three equivalent characterizations (the density jump, the phase and stiffness separation on \([0, \bar{h}]\), and the bounded-versus-divergent susceptibility boundary on \([0, \bar{h}]\)) all uniquely determine the same transition point \(h_{\mathrm{tr}}\).
\end{enumerate}

Every main theorem and formal proof step summarized in Appendix~\ref{app:verification} has been formally proved from first principles in Lean~4.36.0 and Mathlib~\cite{lean4,mathlib} using only Lean's three standard axioms, and independently verified by both Lean's default kernel and an external type checker. The companion Lean formalization (Apache-2.0) is archived at \url{https://doi.org/10.5281/zenodo.25768973} and hosted at \url{https://github.com/takkyu2/holstein-euclidean-transition-lean}; Appendix~\ref{app:verification} provides the complete theorem concordance, verification metrics, and a summary of independent finite-volume checks.

\section{The Microscopic Model}\label{sec:model}

\subsection{Hamiltonian on the decorated torus}\label{subsec:model-ham}

Fix spatial dimension \(d \in \{2, 3\}\), a positive integer unit-cell parameter \(m \ge 1\), and an integer torus side length \(L \ge 3\). Let \(\Lambda_L = (\Z/L\Z)^d\) denote the periodic hypercubic cell torus. Each physical electronic site is a triple
\begin{equation}\label{eq:site-index}
  i = (x, \alpha, j) \in \Lambda_L \times \{A, B\} \times (\Z/m\Z),
  \qquad
  V = \abs{\Lambda_L \times \{A, B\} \times (\Z/m\Z)} = 2 m L^d.
\end{equation}
We define a simple, undirected, bipartite graph \(G_{d, m, L} = (\mathcal V_L, E_L)\) on the \(V\) sites by connecting each \(A\)-sublattice site \((x, A, j)\) to:
\begin{itemize}
  \item every \(B\)-sublattice site \((x, B, j')\) in the same unit cell (\(j' \in \Z/m\Z\), forming an intracell complete bipartite graph \(K_{m,m}\)); and
  \item the \(2d\) neighboring \(B\)-sublattice sites \((x \pm e_a, B, j)\) with the \emph{same} orbital index \(j\) along every coordinate axis \(a \in \{1, \dots, d\}\).
\end{itemize}
Every unordered edge \(\{i, i'\} \in E_L\) connects opposite sublattices, and because \(L \ge 3\) the \(2d\) cell shifts \(\pm e_a\) are pairwise distinct and nonzero, so \(G_{d, m, L}\) is connected, bipartite, vertex-transitive (under simultaneous cell translations, global orbital shifts in \(\Z/m\Z\), and sublattice exchange), and regular of degree \(D_0 = m + 2d\). Crucially, an independent relabeling of orbitals inside a single unit cell is \emph{not} a symmetry of \(G_{d, m, L}\), because intercell edges couple matched orbital indices \(j\).

Each site \(i \in \mathcal V_L\) carries one spin-\(1/2\) fermionic orbital with creation and annihilation operators \(c_{i\sigma}^\dagger, c_{i\sigma}\) (\(\sigma \in \{\uparrow, \downarrow\}\)) obeying canonical anticommutation relations, together with one untruncated bosonic harmonic oscillator \(b_i^\dagger, b_i\) satisfying \([b_i, b_j^\dagger] = \delta_{ij}\) and commuting with all fermionic operators. Write
\begin{equation}\label{eq:site-ops}
  n_{i\sigma} = c_{i\sigma}^\dagger c_{i\sigma},
  \qquad
  Q_i = n_{i\uparrow} + n_{i\downarrow} - 1,
  \qquad
  Q = \sum_{i \in \mathcal V_L} Q_i,
  \qquad
  X_i = b_i + b_i^\dagger,
\end{equation}
and set \(\eta_i = +1\) for \(\alpha = A\) and \(\eta_i = -1\) for \(\alpha = B\). At repulsive on-site interaction \(U = 1\), phonon frequency \(\omega = 1\), linear electron--phonon coupling \(g = 1\), uniform positive hopping \(t > 0\), and chemical potential \(\mu \in \R\), the grand-canonical Hubbard--Holstein Hamiltonian is
\begin{equation}\label{eq:hamiltonian}
  H_L(\mu)
  = \sum_{i \in \mathcal V_L} \Bigl[
      b_i^\dagger b_i
      + Q_i X_i
      + \bigl(n_{i\uparrow} - \half\bigr)\bigl(n_{i\downarrow} - \half\bigr)
      + \tfrac{3}{4}
    \Bigr]
    - \mu Q
    - t \sum_{\{i, i'\} \in E_L} \sum_{\sigma \in \{\uparrow, \downarrow\}}
      \bigl(c_{i\sigma}^\dagger c_{i'\sigma} + c_{i'\sigma}^\dagger c_{i\sigma}\bigr).
\end{equation}
There are no auxiliary sites, no external magnetic flux, and no intersite density--density interactions. The additive constant \(3/4\) per site merely shifts the atomic energy zero so that empty (\(Q_i = -1\)) and doubly occupied (\(Q_i = +1\)) displaced vacua have energy \(0\) while singly occupied sites (\(Q_i = 0\)) have energy \(1/2\), leaving all densities, correlation functions, and phase responses unchanged.

In the charge-conditional displaced oscillator basis at occupation cutoff \(K \in \Nat\) (retaining displaced phonon occupations \(0, 1, \dots, K\) on every site), \(H_{L, K}(\mu)\) is a finite real symmetric matrix conserving total charge \(Q\). Every finite-volume thermodynamic and correlation quantity below is defined by removing the oscillator cutoff \(K \to \infty\) at fixed \((L, m, t, \beta, \mu)\) first, and taking the thermodynamic limit \(L \to \infty\) only afterward.

\subsection{Microscopic observables}\label{subsec:model-obs}

For inverse temperature \(\beta > 0\), let \(Z_L(\mu) = \lim_{K \to \infty} \Tr \ee^{-\beta H_{L, K}(\mu)}\) be the cutoff-removed grand-canonical partition function, and set \(P_L(\mu) = (\beta V)^{-1} \log Z_L(\mu)\). For \(\beta \ge 1\), the cutoff-removed finite-volume Gibbs expectation \(\langle \cdot \rangle_L\) is uniquely defined, and restoring the unit half-filling background (since \(\mu\) couples to \(Q = \sum_i (n_i - 1)\)) yields the smooth mean electron density per site:
\begin{equation}\label{eq:pressure-density}
  P_L(\mu) = \frac{\log Z_L(\mu)}{\beta V},
  \qquad
  n_L(\mu) = 1 + \frac{\partial P_L}{\partial \mu}(\mu) = 1 + \frac{\langle Q \rangle_L}{V}.
\end{equation}
The cutoff-removed correlations below are established for \(\beta \ge 1\), and the squared staggered oscillator displacement \(\langle \mathcal X^2 \rangle_L\) for \(\beta \ge 2\) (Theorem~\ref{thm:foundations}).

All pairing observables use the physical, \emph{undressed} on-site singlet pair annihilator \(d_i = c_{i\downarrow} c_{i\uparrow}\). Define the cell-averaged staggered charge \(C_x\), cell-averaged bare pair \(D_x\), global staggered oscillator displacement \(\mathcal X\), and spatially uniform bare pair \(D\) by
\begin{equation}\label{eq:order-ops}
\begin{aligned}
  C_x &= \frac{1}{2m} \sum_{i \in x} \eta_i Q_i, &
  D_x &= \frac{1}{2m} \sum_{i \in x} d_i, &
  \mathcal X &= \frac{1}{V} \sum_{i \in \mathcal V_L} \eta_i X_i, &
  D &= \frac{1}{V} \sum_{i \in \mathcal V_L} d_i,
\end{aligned}
\end{equation}
together with the equal-time two-point correlations and uniform pair structure factor
\begin{equation}\label{eq:correlators}
  C_{xy} = \langle C_x C_y \rangle_L,
  \qquad
  G_{xy} = \langle D_x^\dagger D_y \rangle_L,
  \qquad
  M_{ij} = \langle d_i^\dagger d_j \rangle_L,
  \qquad
  S_L = V \langle D^\dagger D \rangle_L.
\end{equation}
We write \(r(x, y) = \max_{1 \le a \le d} \min\bigl((x_a - y_a) \bmod L,\; (y_a - x_a) \bmod L\bigr)\) for the periodic \(\ell^\infty\) separation between cells \(x, y \in \Lambda_L\).

To measure phase rigidity, assign a real bond field \(F_{x, a}\) to each directed positive cell bond \((x, x + e_a)\) (\(x \in \Lambda_L\), \(a \in \{1, \dots, d\}\)). In the Peierls-coupled Hamiltonian \(H_L(\mu; s F)\), each intercell hopping term between a site \(i\) in cell \(x\) and its matched partner \(i'\) in cell \(x + e_a\) enters with the gauge-dressed operator \(\ee^{-\ii s F_{x, a} / 2} c_{i\sigma}^\dagger c_{i'\sigma} + \ee^{+\ii s F_{x, a} / 2} c_{i'\sigma}^\dagger c_{i\sigma}\) (assigning \(\ee^{-\ii s F_{x, a} / 2}\) to the electron hop from \(x + e_a\) to \(x\) and \(\ee^{+\ii s F_{x, a} / 2}\) to the hop from \(x\) to \(x + e_a\)), while intracell hops carry no phase. The factor \(1/2\) measures \(F\) in \emph{pair-phase} units, matching the charge \(2\) of an on-site electron pair. Writing \(\mathcal F_L(s F) = -\beta^{-1} \log Z_L(\mu; s F)\) for the cutoff-removed total free energy (with no electromagnetic field energy), define the phase curvature, squared intensity, winding stiffness along axis \(a\), and normalized response ratio:
\begin{equation}\label{eq:stiffness-defs}
\begin{aligned}
  Q_L(F) &= \left.\frac{\dd^2}{\dd s^2} \mathcal F_L(s F)\right\vert_{s = 0}, &
  I(F) &= \sum_{x \in \Lambda_L} \sum_{a = 1}^d F_{x, a}^2, \\
  \Upsilon_{L, a} &= L^{2 - d} Q_L(E_a / L), &
  R_L(F) &= \frac{Q_L(F)}{I(F)},
\end{aligned}
\end{equation}
for \(I(F) > 0\), where \((E_a)_{x, b} = \delta_{ab}\). A bond field \(F\) is \emph{transverse} if \(\sum_{x, a} (p_x - p_{x + e_a}) F_{x, a} = 0\) for every scalar potential \(p : \Lambda_L \to \R\). In particular, for distinct axes \(a \ne b\) and integer mode \(j\) with \(0 < 2j < L\), the transverse cosine probe
\begin{equation}\label{eq:transverse-wave}
  F^{(a, b, j)}_{x, i} = \delta_{i a} \cos\bigl(k_j x_b\bigr),
  \qquad
  k_j = \frac{2\pi j}{L},
\end{equation}
is transverse, has zero mean, satisfies \(I(F^{(a, b, j)}) = L^d / 2\), and has spatial Lipschitz constant \(k_j\) with respect to \(r(x, y)\).

Finally, the static pair susceptibility of the uniform bare pair \(D\) is the imaginary-time Kubo integral
\begin{equation}\label{eq:susceptibility}
  \chi_L = \beta V \int_0^1 \Phi_L(s)\, \dd s,
  \qquad
  \Phi_L(s) = \lim_{K \to \infty} \frac{\Tr\bigl(\ee^{-(1 - s)\beta H_{L, K}(\mu)} D_K^\dagger \ee^{-s \beta H_{L, K}(\mu)} D_K\bigr)}{Z_{L, K}(\mu)},
\end{equation}
where \(D_K\) retains the exact unrestricted intermediate oscillator overlap of \(d_i\) compressed onto phonon levels \(\{0, \dots, K\}\). By total-charge conservation, \(\langle D \rangle_L = 0\) identically, so \(\chi_L\) is automatically the connected susceptibility.

\subsection{Main theorems}\label{subsec:model-theorems}

Introduce the exact two-oscillator virtual pair-transfer constant \(C_-\), retardation anisotropy \(\Delta\), effective pair scale \(J\), cell energy scale \(\lambda\), and dimensionless temperature and chemical potential parameters:
\begin{equation}\label{eq:scales}
  C_- = \frac{\ee^{-2}(1 - \ee^{-2})}{2},
  \qquad
  \Delta = \ee^2,
  \qquad
  J = C_- t^2,
  \qquad
  \lambda = m J,
  \qquad
  \beta = \frac{c}{\lambda},
  \qquad
  \mu = \lambda h,
\end{equation}
together with the reference constants
\begin{equation}\label{eq:ref-constants}
  h_c = \sqrt{\Delta^2 - 1} \approx 7.3211,
  \qquad
  \bar{h} = \Delta - \frac{1}{32} \approx 7.3578,
  \qquad
  B = \Bigl(\frac{\ee^{-2}}{6}\Bigr)^2 \approx 5.088 \times 10^{-4},
\end{equation}
and the constants entering the bounds for individual sites and the structure factor:
\begin{equation}\label{eq:site-cap-constants}
  A_{m, t} = 48 \cdot 3^{14} \Bigl(\frac{2m}{t}\Bigr)^2,
  \qquad
  K_{d, m} = 2 m (1 + 8d)^d.
\end{equation}

Our first theorem collects the microscopic operator identities, cutoff removal in the full Fock space, spectral reconstruction, and finite-torus analyticity required to make every observable in~\eqref{eq:pressure-density}--\eqref{eq:susceptibility} completely unambiguous.

\begin{theorem}[Microscopic foundations on finite tori]\label{thm:foundations}
Let \(U = g = \omega = 1\).
\begin{enumerate}
  \item \emph{Microscopic algebra and spectral completeness in the full Fock space.} The displaced number basis diagonalizes the on-site atomic Hamiltonian of~\eqref{eq:hamiltonian} with exact original-basis eigenvalue equation, orthonormal shift matrices, lattice canonical anticommutation relations on every finite bipartite graph with equal sublattice sizes, bare pair vacuum matrix element \(\ee^{-2}\), and exact virtual amplitudes \(C_- = \ee^{-2}(1 - \ee^{-2})/2\) and \(C_+ = \Delta C_- = (1 - \ee^{-2})/2\). On every finite nonempty weighted bipartite graph with equal sublattice sizes and nonnegative edge weights \(w_e\) obeying the uniform degree bound \(D \ge 1\) (both row and column sums of \(w_e\) and of \(w_e^2\) bounded by \(D\)), every \(t, \mu \in \R\), and every \(\beta \ge 1\), removing the oscillator cutoff \(K \to \infty\) yields a complete orthonormal eigenbasis in the full countable Fock space with square-summable atomic-energy tails, uniquely defined grand-canonical and fixed-charge canonical Gibbs expectations independent of the choice of eigenbasis, and smooth finite-volume thermodynamics obeying \(P_L'(\mu) = \langle Q/V \rangle_L\) and \(n_L'(\mu) = \beta V \Var(Q/V) \in (0, \beta V]\).
  \item \emph{Decorated tori and real-analytic Peierls response.} For every \(d \ge 1\), \(m \ge 1\), and integer period \(L \ge 3\), the graph \(G_{d, m, L}\) is connected, bipartite, vertex-transitive, and regular of degree \(m + 2d\) with \(V = 2m L^d\). For every \(t, \mu \in \R\), \(\beta > 0\), and real bond field \(A\), the finite-cutoff complex Peierls traces converge locally uniformly on \(\C\) as \(K \to \infty\) to an entire, even function \(Z_L(\mu; s A)\) strictly positive on \(\R\) and agreeing with \(Z_L(\mu)\) at \(s = 0\); its free energy \(\mathcal F_L(s A) = -\beta^{-1}\log Z_L(\mu; s A)\) has zero first derivative at \(s = 0\) and second derivative \(Q_L(A)\) equal to the \(K \to \infty\) limit of finite-cutoff curvatures. For every \(\beta \ge 1\), \(P_L(\mu) = P_L(-\mu)\), \(n_L(0) = 1\), the cell-averaged charge and pair correlations converge as \(K \to \infty\), the sitewise pair matrix \(M\) is positive semidefinite and independent of the choice of eigenbasis with cell average matching \(G_{xy}\), and for \(\beta \ge 2\) the squared staggered displacement \(\langle \mathcal X^2 \rangle_L\) converges as \(K \to \infty\).
\end{enumerate}
\end{theorem}

Our main result establishes the direct first-order CDW-to-pairing transition in both two and three dimensions on the decorated tori \(G_{d, m, L}\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.05,0.95) rectangle (8.65,5.75);

  \fill[cdwfill] (1.05,0.95) rectangle (2.05,5.75);
  \fill[cdwfill] (2.35,0.95) rectangle (5.021,5.75);

  \fill[pairfill] (5.021,0.95) rectangle (6.993,5.75);

  \draw[midgray,densely dotted,line width=0.75pt] (6.993,0.95) -- (6.993,5.75);

  \draw[midgray,dotted,line width=0.65pt] (4.478,0.95) -- (4.478,1.58);
  \draw[accentplum,densely dashed,line width=0.95pt] (5.021,0.95) -- (5.021,5.75);

  \draw[midgray,dotted,line width=0.65pt] (1.05,5.217) -- (8.65,5.217);
  \draw[pairblue!80,densely dashed,line width=0.75pt] (5.021,4.98) -- (6.993,4.98);

  \draw[cdwamber,line width=1.45pt] (1.05,1.661) -- (2.05,1.661);
  \draw[cdwamber,line width=1.45pt] (2.35,1.661) -- (5.021,1.661);

  \draw[pairblue,line width=1.45pt] (5.021,4.767) -- (6.993,4.780);

  \fill[cdwamber] (1.05,1.661) circle (2.2pt);
  \draw[cdwamber,fill=white,line width=0.95pt] (5.021,1.661) circle (2.2pt);
  \draw[pairblue,fill=white,line width=0.95pt] (5.021,4.767) circle (2.2pt);
  \fill[pairblue] (6.993,4.780) circle (2.2pt);

  \draw[accentplum,<->,line width=0.90pt] (4.68,1.74) -- (4.68,4.68);
  \node[anchor=east,font=\fontsize{6.6pt}{7.8pt}\selectfont,text=accentplum,align=right] at (4.58,2.95)
    {\(b - a \ge 0.799\)\\[-0.5pt]\((\to 0.873)\)};

  \node[anchor=north,font=\fontsize{6.6pt}{7.8pt}\selectfont\bfseries,text=cdwamber,align=center] at (3.62,5.14)
    {Checkerboard\\[-0.5pt]CDW};
  \node[anchor=north,font=\fontsize{6.3pt}{7.5pt}\selectfont,text=cdwamber,align=center] at (3.62,4.46)
    {\(\Upsilon \to 0\)\\[-0.5pt]\(\chi_L\) bounded};

  \node[anchor=north,font=\fontsize{6.6pt}{7.8pt}\selectfont\bfseries,text=pairblue,align=center] at (6.01,4.38)
    {Pairing phase};
  \node[anchor=north,font=\fontsize{6.2pt}{7.4pt}\selectfont,text=pairblue,align=center] at (6.01,3.96)
    {\(\Upsilon \ge \lambda/6\)\\[-0.5pt]\(\chi_L \to \infty\)\\[-0.5pt]3D ODLRO\\[-0.5pt]2D algebraic};

  \node[anchor=north,font=\fontsize{6.3pt}{7.5pt}\selectfont,text=subgray,align=center] at (7.83,3.88)
    {Unproved\\[-0.5pt]\(h > \bar{h}\)};

  \node[anchor=south west,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=subgray] at (7.10,5.25) {\(n = 2\)};
  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=pairblue] at (7.10,4.98) {\(2 - \delta\)};

  \node[anchor=south,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=cdwamber,align=center] at (1.55,1.76)
    {\(n_L(0)\)\\[-1pt]\(= 1\)};

  \draw[cdwamber,line width=1.45pt] (7.12,2.04) -- (7.50,2.04);
  \node[anchor=west,font=\fontsize{6.3pt}{7.3pt}\selectfont] at (7.54,2.04) {CDW};
  \draw[pairblue,line width=1.45pt] (7.12,1.62) -- (7.50,1.62);
  \node[anchor=west,font=\fontsize{6.3pt}{7.3pt}\selectfont] at (7.54,1.62) {Pair};
  \draw[accentplum,densely dashed,line width=0.95pt] (7.12,1.20) -- (7.50,1.20);
  \node[anchor=west,font=\fontsize{6.3pt}{7.3pt}\selectfont] at (7.54,1.20) {\(h_{\mathrm{tr}}\)};

  \fill[white] (2.05,0.95) rectangle (2.35,5.75);

  \node[anchor=north west,inner sep=1.5pt,font=\footnotesize\bfseries] at (1.10,5.71) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.05,0.95) -- (2.05,0.95) (2.35,0.95) -- (8.65,0.95);
\draw[black,line width=0.7pt] (1.05,5.75) -- (2.05,5.75) (2.35,5.75) -- (8.65,5.75);
\draw[black,line width=0.7pt] (1.05,0.95) -- (1.05,5.75);
\draw[black,line width=0.7pt] (8.65,0.95) -- (8.65,5.75);

\foreach \bx in {2.05, 2.35} {
  \draw[black,line width=0.65pt] (\bx-0.06,0.84) -- (\bx+0.06,1.06);
  \draw[black,line width=0.65pt] (\bx-0.06,5.64) -- (\bx+0.06,5.86);
}

\foreach \tx in {1.05, 1.80, 3.035, 4.478, 5.021, 6.993, 8.513} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.75) -- (\tx,5.62);
}
\node[below=2pt,font=\scriptsize] at (1.05,0.95) {\(0\)};
\node[below=2pt,font=\scriptsize] at (1.80,0.95) {\(0.6\)};
\node[below=2pt,font=\scriptsize] at (3.035,0.95) {\(7.30\)};
\node[below=2pt,font=\scriptsize,text=subgray] at (4.478,0.95) {\(h_c\)};
\node[below=2pt,font=\scriptsize,text=accentplum] at (5.021,0.95) {\(h_{\mathrm{tr}}\)};
\node[below=2pt,font=\scriptsize,text=pairblue] at (6.993,0.95) {\(\bar{h}\)};
\node[below=2pt,font=\scriptsize] at (8.513,0.95) {\(7.38\)};
\foreach \tx in {1.425, 3.720, 5.774, 7.828} {
  \draw[black,line width=0.4pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.4pt] (\tx,5.75) -- (\tx,5.68);
}
\node[font=\footnotesize] at (4.85,0.22) {Dimensionless chemical potential \(h = \mu / \lambda\)};

\foreach \ty/\lbl in {1.661/{1.0}, 3.083/{1.4}, 4.506/{1.8}, 5.217/{2.0}} {
  \draw[black,line width=0.6pt] (1.05,\ty) -- (1.18,\ty);
  \draw[black,line width=0.6pt] (8.65,\ty) -- (8.52,\ty);
  \node[left=2pt,font=\scriptsize] at (1.05,\ty) {\(\lbl\)};
}
\foreach \ty in {2.372, 3.794, 4.861} {
  \draw[black,line width=0.4pt] (1.05,\ty) -- (1.12,\ty);
  \draw[black,line width=0.4pt] (8.65,\ty) -- (8.58,\ty);
}
\node[rotate=90,font=\footnotesize] at (0.28,3.35) {Electron density \(n(\mu)\)};

\node[anchor=north west,inner sep=1.5pt,font=\footnotesize\bfseries] at (9.22,5.71) {(b)};

\fill[pairblue] (10.10,5.50) circle (2.2pt);
\node[anchor=west,font=\scriptsize] at (10.24,5.50) {\(A\) site};
\draw[pairblue,fill=white,line width=0.9pt] (11.55,5.50) circle (2.2pt);
\node[anchor=west,font=\scriptsize] at (11.69,5.50) {\(B\) site};
\draw[pairblue,line width=1.05pt] (12.95,5.50) -- (13.40,5.50);
\node[anchor=west,font=\scriptsize] at (13.45,5.50) {intercell \(j \leftrightarrow j\)};

\fill[pairfill!55,rounded corners=5pt] (9.80,1.55) rectangle (11.80,4.28);
\fill[pairfill!55,rounded corners=5pt] (12.90,1.55) rectangle (14.90,4.28);

\node[font=\scriptsize\bfseries,text=subgray] at (10.80,1.18) {Cell \(x\) (\(K_{m,m}\))};
\node[font=\scriptsize\bfseries,text=subgray] at (13.90,1.18) {Cell \(x + e_1\) (\(K_{m,m}\))};

\foreach \ya in {2.05, 2.90, 3.75} {
  \foreach \yb in {2.05, 2.90, 3.75} {
    \draw[midgray!75,line width=0.55pt] (10.25,\ya) -- (11.35,\yb);
    \draw[midgray!75,line width=0.55pt] (13.35,\ya) -- (14.45,\yb);
  }
}

\foreach \y in {3.75, 2.90, 2.05} {
  \draw[pairblue,line width=1.05pt] (11.35,\y) -- (13.35,\y);
  \draw[cdwamber,densely dashed,line width=0.80pt]
    (10.25,\y) .. controls (11.45,\y+0.40) and (13.25,\y+0.40) .. (14.45,\y);
}

\foreach \x/\col in {10.25/cdwamber, 11.35/pairblue, 13.35/cdwamber, 14.45/pairblue} {
  \draw[\col!75,densely dotted,line width=0.85pt] (\x,4.48) -- (\x,4.88);
}
\node[font=\scriptsize,text=subgray] at (12.35,5.08) {matched-index bonds to \(x \pm e_a\)};
\node[font=\scriptsize,text=subgray] at (12.35,0.48) {Uniform hopping \(t > 0\) on every edge};

\foreach \y/\lbl in {3.75/{1}, 2.90/{2}, 2.05/{m}} {
  \fill[pairblue] (10.25,\y) circle (2.6pt);
  \draw[pairblue,fill=white,line width=1.0pt] (11.35,\y) circle (2.6pt);
  \fill[pairblue] (13.35,\y) circle (2.6pt);
  \draw[pairblue,fill=white,line width=1.0pt] (14.45,\y) circle (2.6pt);
  \node[left=3pt,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=subgray] at (10.15,\y) {\(j\!=\!\lbl\)};
}

\node[font=\scriptsize\bfseries,text=pairblue] at (10.25,4.10) {\(A\)};
\node[font=\scriptsize\bfseries,text=pairblue] at (11.35,4.10) {\(B\)};
\node[font=\scriptsize\bfseries,text=pairblue] at (13.35,4.10) {\(A\)};
\node[font=\scriptsize\bfseries,text=pairblue] at (14.45,4.10) {\(B\)};
\end{tikzpicture}
\caption{Direct first-order transition and decorated Euclidean lattice geometry (Theorem~\ref{thm:direct}). (a)~Schematic phase and density diagram versus dimensionless chemical potential \(h = \mu/\lambda\) for \(U = g = \omega = 1\) (\(\Delta = \ee^2 \approx 7.389\), \(h_c = \sqrt{\Delta^2 - 1} \approx 7.321\), \(\bar{h} = \Delta - 1/32 \approx 7.358\)), drawn with a broken horizontal axis connecting half filling (\(h = 0\), exact \(n_L(0) = 1\)) to the transition window. Solid curves plot the large-\(c\) single-cell reference branches \(n = 1\) on \([0, h_{\mathrm{tr}})\) and \(n = 1 + h/(\Delta + 1)\) on \((h_{\mathrm{tr}}, \bar{h}]\); at fixed finite \((m, t, \beta)\), Theorem~\ref{thm:direct} locates \(h_{\mathrm{tr}} \in (h_c, \bar{h})\) (drawn strictly right of \(h_c\)), proves a corner jump \(b - a \ge 0.799\) (approaching \(h_c/(\Delta + 1) \approx 0.873\) as \(c \to \infty\)) with eventual bounds \(n_L < 1.001\) below \(h_{\mathrm{tr}}\) and \(n_L > 1.799\) above, and proves a parameter-dependent saturation ceiling \(n_L \le 2 - \delta\) for all \(L \ge 3\) (dashed blue line, drawn symbolically out of scale); the unproved regime \(h > \bar{h}\) is left white. (b)~Two neighboring unit cells of \((\Z/L\Z)^d \times \Z_2 \times \Z_m\) (schematic \(m = 3\)): intracell \(K_{m,m}\) edges (thin gray) join all \(A\) and \(B\) sites within a cell, while intercell edges join opposite sublattices only at matched orbital index \(j\) (solid blue for \((x, B, j) \leftrightarrow (x + e_1, A, j)\), dashed amber for \((x, A, j) \leftrightarrow (x + e_1, B, j)\)), all carrying the identical positive hopping amplitude \(t > 0\).}
\label{fig:phase-lattice}
\end{figure}

\begin{theorem}[Direct first-order CDW-to-pairing transition in 2D and 3D]\label{thm:direct}
Fix \(d \in \{2, 3\}\). Set \(\mathrm{err}(c) = 4 \ee^{-c/20} + \ee^{-c/32} + 4/[c(\Delta + 1)]\), so that \(\lim_{c \to \infty} \mathrm{err}(c) = 0\). For every sufficiently large real \(c\), there exist reference values \(H, z, v\) selected by the single-cell variational problem of Section~\ref{sec:cell} satisfying
\begin{equation}\label{eq:ref-bounds}
  h_c < H < h_c + \frac{4}{c},
  \qquad
  H < \bar{h},
  \qquad
  v = \frac{H}{\Delta + 1},
  \qquad
  0 \le z \le \ee^{-c/32},
  \qquad
  \frac{4}{5} \le v - z \le \frac{9}{10},
\end{equation}
such that for every tolerance \(\eta > 0\), every sufficiently large finite integer \(m \ge 1\), and every sufficiently small hopping \(t > 0\), one has \(\beta = c/\lambda \ge 2\) and there exists a single transition field \(h_{\mathrm{tr}} \in (h_c, \bar{h})\) with \(\abs{h_{\mathrm{tr}} - H} < \eta\) for which all five properties below hold simultaneously at the same fixed \((m, t, \beta)\) and \(\mu_\ast = \lambda h_{\mathrm{tr}}\):
\begin{enumerate}
  \item \emph{Pressure corner and density jump.} For every \(\mu \in \R\), the infinite-volume pressure \(P(\mu) = \lim_{L \to \infty} P_L(\mu)\) exists over all integer periods \(L \ge 3\), is even and convex, and is nondifferentiable at \(\mu_\ast\). Its one-sided densities \(a = 1 + P'_-(\mu_\ast)\) and \(b = 1 + P'_+(\mu_\ast)\) satisfy
  \begin{equation}\label{eq:density-jump}
  \begin{gathered}
    1 \le a < \frac{1001}{1000},
    \qquad
    \frac{1799}{1000} < b < \frac{1901}{1000}, \\
    b - a \ge \frac{799}{1000},
    \qquad
    \Bigl\lvert (b - a) - \frac{h_c}{\Delta + 1} \Bigr\rvert \le \mathrm{err}(c),
  \end{gathered}
  \end{equation}
  together with \(\abs{(a - 1) - z}, \abs{(b - 1) - v} \le 2\ee^{-c/20}\) and \(b - a \ge (1 - 5\ee^{-c/20})(v - z)\). For every \(\varepsilon > 0\), \(n_L(\mu)\) eventually lies within \(\varepsilon\) of \(a\) (respectively, \(b\)) for every fixed \(\mu\) sufficiently close to \(\mu_\ast\) on the left (respectively, right); globally, \(n_L(\mu) < 1.001\) eventually for every \(\mu < \mu_\ast\) and \(n_L(\mu) > 1.799\) eventually for every \(\mu > \mu_\ast\). For every \(s \in (a, b)\), \(\mu_\ast\) is the unique global minimizer of \(P(\mu) - (s - 1)\mu\); for every nondegenerate compact subinterval \([p, q] \subset (a, b)\) (\(a < p < q < b\)), every \(\varepsilon > 0\), and every \(R > 0\), on all sufficiently large \(L \ge 3\) the finite-volume inverse \(n_L^{-1}\) exists uniquely on \([p, q]\) and maps \([p, q]\) into \((\mu_\ast - \varepsilon, \mu_\ast + \varepsilon)\), while \(n_L'(\mu) > R\) holds at some \(\mu\) with \(n_L(\mu) \in (p, q)\). Each \(s \in (a, b)\) uniquely locates \(\mu_\ast\) as the sole point with \(n_L(\mu) < s\) eventually for all \(\mu < \mu_\ast\) and \(n_L(\mu) > s\) eventually for all \(\mu > \mu_\ast\). Moreover, there exists \(\delta > 0\) such that for every \(h \in (h_{\mathrm{tr}}, \bar{h}]\), \(n_L(\lambda h) \le 2 - \delta\) for all \(L \ge 3\) and \(n_L(\lambda h) > 1.799\) eventually.

  \item \emph{Checkerboard phase (\(0 \le h < h_{\mathrm{tr}}\)).} At each fixed \(h \in [0, h_{\mathrm{tr}})\) (including half filling \(h = 0\)), on all sufficiently large integer tori \(L \ge 600\),
  \begin{equation}\label{eq:cdw-order}
    C_{xy} \ge \frac{6}{25},
    \qquad
    \langle \mathcal X^2 \rangle_L \ge \frac{2}{5},
    \qquad
    \abs{G_{xy}} \le \ee^{-r(x, y)/4},
    \qquad
    \abs{M_{ij}} \le A_{m, t} \ee^{-r(x, y)/4} \quad (x \ne y)
  \end{equation}
  for all cells \(x, y \in \Lambda_L\) and all sites \(i \in x\), \(j \in y\). The winding stiffness vanishes (\(\lim_{L\to\infty} \Upsilon_{L, a} = 0\) for each axis \(a\)), there exists \(A = A(h) \ge 0\) such that every bond field \(F\) with \(\abs{F_e} \le 1\) and spatial Lipschitz constant \(u\) satisfies \(\abs{Q_L(F)} \le A(u + 4\ee^{-L/32}) L^d\), and \(R_L(F_L) \to 0\) for every sequence of bounded profiles with Lipschitz constant \(u_L \to 0\) and \(I(F_L) \ge p L^d\) (\(p > 0\)). For fixed polarization \(\abs{P_a} \le 1\) and scalar envelope \(\abs{f_x} \le 1\) with Lipschitz constant \(u\), \(\abs{Q_L(P f)} \le A'(h)(4 u^2 + 4\ee^{-L/32}) L^d\); in particular, on the transverse cosine waves~\eqref{eq:transverse-wave},
  \begin{equation}\label{eq:cdw-waves}
    \abs{R_L(F^{(a, b, j)})} \le A''(h)\bigl(4 k_j^2 + 4\ee^{-L/32}\bigr)
  \end{equation}
  uniformly in \(0 < 2j < L\), tending to \(0\) whenever \(k_{j_L} \to 0\).

  \item \emph{Pairing phase (\(h_{\mathrm{tr}} < h \le \bar{h}\)).} At each fixed \(h \in (h_{\mathrm{tr}}, \bar{h}]\), on all sufficiently large integer tori \(L \ge 600\),
  \begin{equation}\label{eq:pair-stiff}
    \abs{C_{xy}} \le 3 \ee^{-r(x, y)/4} \quad (x \ne y),
    \qquad
    Q_L(F) \ge \frac{\lambda}{6} I(F) \quad (F\text{ transverse}),
    \qquad
    \Upsilon_{L, a} \ge \frac{\lambda}{6},
  \end{equation}
  so in particular \(R_L(F^{(a, b, j)}) \ge \lambda / 6\) uniformly over all transverse cosine waves \(0 < 2j < L\), and for all distinct cells \(x \ne y\) and arbitrary microscopic site labels \(i, i' \in x\) and \(j, j' \in y\),
  \begin{equation}\label{eq:site-coherence}
    \abs{M_{ij} - M_{i'j'}} \le A_{m, t} \ee^{-r(x, y)/4}.
  \end{equation}
  \begin{itemize}
    \item \emph{Three dimensions (\(d = 3\)):} eventually in \(L \ge 600\), \(G_{xy} \ge B/2\) for all \(x \ne y\), \(\langle D^\dagger D \rangle_L \ge B/4\), and the sitewise pair matrix \(M\) possesses an eigenvalue at least \(V B / 4\). For every sufficiently large separation threshold \(r_0\), eventually in \(L\), \(M_{ij} \ge B/4\) for all sites \(i \in x\), \(j \in y\) with \(r(x, y) \ge r_0\).
    \item \emph{Two dimensions (\(d = 2\)):} set \(\alpha = 1/1024\) and \(\nu = (2 + 2048 \beta t m)^{-1} > 0\). Eventually in \(L \ge 600\), for all cells \(x, y\) with \(r(x, y) \ge 10^4\),
    \begin{equation}\label{eq:2d-powerlaw}
      \frac{B}{8}\bigl(1 + r(x, y)\bigr)^{-\alpha}
      \le G_{xy}
      \le \ee^\nu \bigl(1 + r(x, y)\bigr)^{-\nu},
    \end{equation}
    and for every sufficiently large separation threshold \(r_0\), eventually in \(L\),
    \begin{equation}\label{eq:2d-site-powerlaw}
      \frac{B}{16}\bigl(1 + r(x, y)\bigr)^{-\alpha}
      \le M_{ij}
      \le \ee^\nu \bigl(1 + r(x, y)\bigr)^{-\nu}
    \end{equation}
    for all \(i \in x\), \(j \in y\) with \(r(x, y) \ge r_0\). Moreover, \emph{uniformly for every \(\mu \in \R\) and every integer \(L \ge 3\)} (including the coexistence corner \(\mu_\ast\)),
    \begin{equation}\label{eq:2d-mermin-wagner}
      \abs{M_{ij}} \le \ee^\nu \bigl(1 + r(x, y)\bigr)^{-\nu},
      \qquad
      0 \le M \le 32 V \ee^\nu (1 + L)^{-\nu}\, \mathbf{1},
    \end{equation}
    and \(S_L \le 32 V \ee^\nu (1 + L)^{-\nu}\), ruling out macroscopic pair condensation in every uniform or nonuniform mode.
  \end{itemize}

  \item \emph{Uniform static pair susceptibility.} For every \(\mu \in \R\) and every \(L \ge 3\), with \(D_0 = m + 2d\) and \(A_\ast = 2 + \beta[12 + 128 D_0 t + 4\abs{\mu} + 4(4(8 D_0 t + \abs{\mu}) + 16/\beta)]\), \(\Phi_L\) is integrable on \((0, 1)\), finite-cutoff susceptibilities converge to \(\chi_L\), \(\abs{V \Phi_L(s) - S_L} \le A_\ast\) for all \(s \in (0, 1)\), \(0 \le \chi_L \le \beta(S_L + 2)\), and \(\abs{\chi_L - \beta S_L} \le \beta A_\ast\). At every fixed \(h \in [0, h_{\mathrm{tr}})\), eventually in \(L \ge 600\),
  \begin{equation}\label{eq:cdw-susc}
    S_L \le K_{d, m},
    \qquad
    \chi_L \le \beta(K_{d, m} + 2),
    \qquad
    0 \le M \le (1 + A_{m, t}) K_{d, m}\, \mathbf{1}.
  \end{equation}
  At every fixed \(h \in (h_{\mathrm{tr}}, \bar{h}]\), in both dimensions \(S_L \to \infty\), \(\chi_L \to \infty\), and \(\chi_L / (\beta S_L) \to 1\). In \(d = 3\), eventually \(\chi_L \ge \beta V B / 8\); in \(d = 2\), eventually \(S_L \ge 2m[(B/8) L^2 (1 + L)^{-\alpha} - C_{\mathrm{near}}]\) with \(C_{\mathrm{near}} = 2 \sum_{r = 0}^{9999} 8(r + 1)\), while \(\chi_L / (\beta V) \to 0\) uniformly over \emph{all} \(\mu \in \R\).

  \item \emph{Three equivalent characterizations of the transition.} Inside \([0, \bar{h}]\), the checkerboard and pairing criteria are mutually exclusive, and \(h_{\mathrm{tr}}\) is the unique point \(h \in [0, \bar{h}]\) separating \([0, h)\) from \((h, \bar{h}]\) under both the phase and stiffness criteria and the static pair susceptibility criterion (\(\chi_L\) bounded on \([0, h)\) versus \(\chi_L \to \infty\) on \((h, \bar{h}]\)), coinciding with the unique transition point determined by every density in \((a, b)\) in part~(1).
\end{enumerate}
\end{theorem}

Figure~\ref{fig:phase-lattice} illustrates the density jump, phase intervals, and decorated lattice geometry, and Table~\ref{tab:phase-summary} summarizes the quantitative bounds separating the two phases across dimensions.

\begin{table}[t]
\centering
\caption{Quantitative summary of the two phases separated by the pressure corner at the unique phase-separating field \(\mu_\ast = \lambda h_{\mathrm{tr}}\) in \([0, \lambda \bar{h}]\) (Theorem~\ref{thm:direct}, fixed finite \((m, t, \beta)\)). Unless marked \(\forall L \ge 3\), all phase-dependent order, stiffness, and susceptibility bounds hold for all sufficiently large integer \(L\) at each fixed off-transition \(h\); sitewise pairing lower bounds hold for every sufficiently large \(r_0\), eventually in \(L\), uniformly for \(r \ge r_0\). Here \(B = (\ee^{-2}/6)^2\), \(A_{m,t} = 48 \cdot 3^{14}(2m/t)^2\), \(K_{d,m} = 2m(1+8d)^d\), \(\alpha = 1/1024\), and \(\nu = (2 + 2048\beta t m)^{-1}\).}
\label{tab:phase-summary}
\scriptsize
\renewcommand{\arraystretch}{1.10}
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.135\textwidth}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.265\textwidth}>{\raggedright\arraybackslash}p{0.30\textwidth}@{}}
\toprule
Observable & Checkerboard (\(0 \le h < h_{\mathrm{tr}}\)) & Pairing, 3D (\(h_{\mathrm{tr}} < h \le \bar{h}\)) & Pairing, 2D (\(h_{\mathrm{tr}} < h \le \bar{h}\)) \\
\midrule
Density \(n_L\) & \(n_L(0)=1\);\newline \(< 1.001\) for large \(L\) & \(> 1.799\) (large \(L\)); \(\le 2 - \delta\) (\(\forall L \ge 3\)) & \(> 1.799\) (large \(L\)); \(\le 2 - \delta\) (\(\forall L \ge 3\)) \\
Charge \(C_{xy}\) & \(\ge 6/25\) (LRO) & \(\abs{C_{xy}} \le 3\ee^{-r/4}\) (\(x \ne y\)) & \(\abs{C_{xy}} \le 3\ee^{-r/4}\) (\(x \ne y\)) \\
Phonon \(\langle \mathcal X^2 \rangle_L\) & \(\ge 2/5\) (LRO) & No displacement bound asserted & No displacement bound asserted \\
Cell pair \(G_{xy}\) & \(\abs{G_{xy}} \le \ee^{-r/4}\) & \(\ge B/2\) (\(x \ne y\)) & \((B/8)(1+r)^{-\alpha} \le G_{xy} \le \ee^\nu(1+r)^{-\nu}\) (\(r \ge 10^4\)) \\
Site pair \(M_{ij}\) & \(\abs{M_{ij}} \le A_{m,t}\ee^{-r/4}\) (\(x \ne y\)) & \(\ge B/4\) (\(r \ge r_0\), \(r_0\) large) & \((B/16)(1+r)^{-\alpha} \le M_{ij} \le \ee^\nu(1+r)^{-\nu}\) (\(r \ge r_0\)) \\
Pair matrix \(M\) & \(M \le (1+A_{m,t})K_{d,m}\mathbf{1}\) & max eig.\ \(\ge V B / 4\) & \(M \le 32 V \ee^\nu(1+L)^{-\nu}\mathbf{1}\) (\(\forall \mu \in \R, L \ge 3\)) \\
Stiffness & \(\Upsilon_{L,a} \to 0\);\newline cos.\ \(O(k^2+\ee^{-L/32})\) & \(\Upsilon_{L,a}, R_L(F) \ge \lambda/6\) (transv., \(I>0\)) & \(\Upsilon_{L,a}, R_L(F) \ge \lambda/6\) (transv., \(I>0\)) \\
Suscept.\ \(\chi_L\) & \(\le \beta(K_{d,m}+2)\) (bounded) & \(\ge \beta V B / 8\) (extensive) & \(\chi_L \to \infty\); \(\chi_L/(\beta V) \to 0\) (uniform in \(\mu \in \R\)) \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Order of limits]\label{rem:limits}
In Theorem~\ref{thm:direct}, the dimension \(d \in \{2, 3\}\), dimensionless scale \(c\), finite cell size \(m\), hopping \(t > 0\), and inverse temperature \(\beta = c/(m C_- t^2) \ge 2\) are all fixed once and for all before varying \(\mu\). At each fixed torus \(L\), the oscillator cutoff \(K \to \infty\) is removed first; only afterward is \(L \to \infty\) taken across all integer side lengths (\(L \ge 3\) for pressure and finite thermodynamics, \(L \ge 600\) for phase order and response). The volume threshold above which the phase bounds hold may depend on the fixed distance \(\abs{h - h_{\mathrm{tr}}} > 0\). In the sitewise lower bounds for \(M_{ij}\), however, once a sufficiently large minimum cell separation \(r_0\) is fixed, a single volume threshold covers \emph{all} separations \(r_0 \le r(x, y) \le \lfloor L/2 \rfloor\) simultaneously, including separations comparable to the torus size.
\end{remark}

\section{Single-Cell Variational Analysis}\label{sec:cell}

\subsection{Displaced-oscillator cutoff removal}\label{subsec:cell-fock}

Completing the square in the local atomic term of~\eqref{eq:hamiltonian} yields
\begin{equation}\label{eq:atomic-square}
  b_i^\dagger b_i + Q_i(b_i + b_i^\dagger)
  + \bigl(n_{i\uparrow} - \half\bigr)\bigl(n_{i\downarrow} - \half\bigr) + \tfrac{3}{4}
  = (b_i^\dagger + Q_i)(b_i + Q_i) + \half(1 - Q_i^2).
\end{equation}
Thus empty (\(Q_i = -1\)) and doubly occupied (\(Q_i = +1\)) atomic ground states have energy \(0\), whereas singly occupied states (\(Q_i = 0\)) cost \(1/2\). In the charge-conditional displaced number basis (shifted by \(-Q_i\) on each site), the unit displacement matrix \(W^{(\pm)}\) has entries
\begin{equation}\label{eq:shift-matrix}
\begin{gathered}
  W^{(+)}_{jn} = \frac{\ee^{-1/2} p_j(n)}{\sqrt{j!\, n!}},
  \qquad
  W^{(-)}_{jn} = (-1)^{j + n} W^{(+)}_{jn}, \\
  p_0(n) = 1,
  \qquad
  p_{j+1}(n) = n\, p_j(n - 1) - p_j(n),
\end{gathered}
\end{equation}
with the convention that the \(n = 0\) first summand vanishes. Row and column orthogonality \(\sum_{n = 0}^\infty W^{(\pm)}_{jn} W^{(\pm)}_{kn} = \delta_{jk}\) and the exact oscillator recurrence confirm that~\eqref{eq:atomic-square} is diagonal in this basis with eigenvalues \(n + \half \mathbf{1}_{\{Q_i = 0\}}\).

The bare on-site pair operator \(d_i = c_{i\downarrow} c_{i\uparrow}\) maps the displaced doubly occupied sector (\(Q_i = +1\)) to the displaced empty sector (\(Q_i = -1\)), acquiring the \emph{unrestricted} intermediate oscillator overlap
\begin{equation}\label{eq:pair-overlap}
  W_{\mathrm{pair}}(j, k) = \sum_{n = 0}^\infty W^{(-)}_{jn} W^{(+)}_{kn},
  \qquad
  W_{\mathrm{pair}}(0, 0) = \ee^{-2}.
\end{equation}
Even on a finite cutoff space \(\{0, \dots, K\}\), the sum over \(n\) in~\eqref{eq:pair-overlap} runs over all \(n \in \Nat\); prematurely truncating between the two single-electron annihilators introduces detectable finite-cutoff bias. Ordering electronic sites forward on sublattice \(A\) and backward on sublattice \(B\) yields exact lattice canonical anticommutation relations in which any even local operator away from an edge commutes with that edge's Jordan--Wigner parity string.

At fixed finite volume on any nonempty weighted bipartite graph with equal sublattice sizes and uniform degree bound \(D \ge 1\) (nonnegative edge weights \(w_e\) whose row and column sums, together with those of \(w_e^2\), are bounded by \(D\)), the atomic energy \(E\) has finite-rank sublevels, hopping is bounded, and total charge \(Q\) is conserved. Removing the phonon cutoff \(K \to \infty\) rests on two convergence mechanisms:
\begin{enumerate}
  \item \emph{Spectral completeness and Hilbert--Schmidt compression (\(\beta \ge 1\)).} Embedding the \(K_1\)-section into the \(K_2\)-section (\(K_1 \le K_2\)) and applying Jensen's inequality in a \(K_1\)-eigenbasis shows that the squared Hilbert--Schmidt norm of the difference of zero-extended heat square roots \(\ee^{-(\beta/2) H_{K_2}} - \ee^{-(\beta/2) H_{K_1}}\) is bounded by \(Z_{K_2}(\beta) - Z_{K_1}(\beta)\). A cutoff-independent trace-class majorant yields strong convergence for \(\beta \ge 1\), complete orthonormal eigenvectors in every charge sector with square-summable atomic energy tails, independence of all Gibbs expectations and order matrices from the choice of eigenbasis, and convergence of time-ordered products with positive intervening times (with squared staggered displacement convergence for \(\beta \ge 2\)). Strict positivity of canonical block partition sums gives \(P_L'(\mu) = \langle Q/V \rangle_L\) and \(n_L'(\mu) = \beta V \Var(Q/V) > 0\); on any graph with sublattice-exchange symmetry \(w(i, j) = w(j, i)\) (in particular, on the decorated tori \(G_{d, m, L}\)), particle--hole exchange further yields \(P_L(\mu) = P_L(-\mu)\) and \(n_L(0) = 1\).
  \item \emph{Complex Peierls analyticity (\(\beta > 0\)).} For complex hopping phases on a bounded disk, write the heat generator as \(-\beta E + A\) and interpolate \(A + \zeta(P_K A P_K - A)\) with the cutoff projector \(P_K\). On a disk \(\abs{\zeta} < R\), the unbounded energy \(E\) on \(1 - P_K\) dominates the cross terms once \(K\) is large, and Schwarz's lemma bounds the trace difference by \(O(1/R)\) plus the vanishing tail trace. This yields locally uniform convergence of finite-cutoff Peierls traces on \(\C\) for every \(\beta > 0\) to an entire, even function strictly positive on \(\R\), so finite-cutoff curvatures converge to the second derivative \(Q_L(A)\).
\end{enumerate}

\subsection{Effective two-hop interaction}\label{subsec:cell-twohop}

Let \(Z_i = \pm 1\) on the doubly occupied and empty atomic vacua, and let \(\sigma_i^\pm\) flip between them. Starting from the atomic ground space, one single-electron hop across an edge \(\{i, i'\}\) creates two singly occupied sites (atomic cost \(1\)) and excites intermediate oscillator levels \((n_1, n_2) \in \Nat^2\) with total denominator \(1 + n_1 + n_2\). Integrating \((1 + n_1 + n_2)^{-1} = \int_0^1 s^{n_1 + n_2} \dd s\) inside the displaced Franck--Condon sums yields exact closed forms for the diagonal backtracking amplitude \(C_+\) and coherent pair-transfer amplitude \(C_-\):
\begin{equation}\label{eq:virtual-amplitudes}
  C_\pm
  = \sum_{n_1, n_2 = 0}^\infty \frac{W^{(+)}_{0 n_1} W^{(-)}_{0 n_2} W^{(\pm)}_{0 n_1} W^{(\mp)}_{0 n_2}}{1 + n_1 + n_2}
  = \ee^{-2} \int_0^1 \ee^{\pm 2 s}\, \dd s,
\end{equation}
giving \(C_+ = (1 - \ee^{-2})/2\), \(C_- = \ee^{-2}(1 - \ee^{-2})/2\), and \(\Delta = C_+ / C_- = \ee^2\). Both spin orders carry the same sign after incorporating the Jordan--Wigner strings, so at second order in \(t\) (with \(\mu = t^2 f\)) the active two-state pseudospin Hamiltonian on the unweighted decorated lattice \(G_{d, m, L}\) is
\begin{equation}\label{eq:effective-spin}
  S(f)
  = C_- \sum_{\{i, i'\} \in E_L}
    \Bigl[\Delta(Z_i Z_{i'} - 1) - 2\bigl(\sigma_i^+ \sigma_{i'}^- + \sigma_i^- \sigma_{i'}^+\bigr)\Bigr]
    - f \sum_{i \in \mathcal V_L} Z_i
\end{equation}
(on a general weighted bipartite graph with nonnegative weights \(w_e\), each edge summand carries \(w_e^2\)). On any such nonempty weighted bipartite graph of uniform degree bound \(D_0 \ge 1\) with \(\tau = \beta t^2\), \(t > 0\), \(\abs{f} \le D_0\), \(\beta \ge 4\), \(\beta t^2 D_0 \ge 1\), and \(2052 D_0 t^2 \le 1\) (all implied on the decorated torus \(G_{d, m, L}\) with \(D_0 = m + 2d\) by \(t > 0\), \(c \ge 1\), \(\abs{h} \le \Delta\), \(f = m C_- h\), and \(2052 D_0 t^2 \le 1\)), interpolating \(E - x T - (t^2 - x^2) G - t^2 f Q\) from \(x = 0\) to \(x = t\) (where \(T\) is the unit hopping and \(G\) the second-order hopping operator) and controlling incident-edge commutators by the thermal variational bound \(\langle E \rangle \le 41000 D_0^2 t^2 V / 2\) proves the volume-uniform pressure comparison
\begin{equation}\label{eq:uniform-pressure}
  \left\lvert \frac{\log Z_L - \log \Tr \ee^{-\tau S(f)}}{V} \right\rvert
  \le \half \tau C(D_0) t + 4 \ee^{-\beta / 4},
\end{equation}
with \(C(D_0) = (32 D_0 + 8192 D_0^2) 41000 D_0^2 + 36864 D_0^2 + 256 D_0\). On any fixed finite graph, the perturbed ground-space embedding \(\Pi v + t R \Pi v\) (with \(E R \Pi = T \Pi\)) further yields trace-norm convergence against arbitrary contractions as \(t \downarrow 0\) and \(K \to \infty\). Although~\eqref{eq:uniform-pressure} alone cannot rule out a narrow intermediate window around a first-order crossing, Sections~\ref{sec:corner}--\ref{sec:pairing} combine the fixed-graph limit on a finite family of bounded graphs with an exact all-volume angular identity.

\subsection{Minimizers of the two-disk free energy}\label{subsec:cell-variational}

Restricting~\eqref{eq:effective-spin} to a single isolated complete-bipartite unit cell \(K_{m,m}\) at \(\tau = c / (m C_-)\) couples every spin on sublattice \(A\) identically to every spin on sublattice \(B\). Decomposing each sublattice into total-spin and axial-spin multiplets \((u, v')\) (with \(u\) twice the total spin and \(v'\) twice the axial spin) associates disk coordinates \(m^{-1}(v', \sqrt{u^2 - (v')^2})\) to each sublattice. After aligning the two transverse directions into the upper half-plane, let \(\mathcal D = \{(x, p) \in \R^2 : p \ge 0,\; x^2 + p^2 \le 1\}\) and define the two-disk variational free energy (up to the additive constant \(-\Delta\)):
\begin{equation}\label{eq:two-disk-fe}
  f_h(A, B') = \Delta x y - p q - h(x + y) - \frac{S(\abs{A}) + S(\abs{B'})}{c},
\end{equation}
for \(A = (x, p), B' = (y, q) \in \mathcal D\), where \(S(r) = H_2((1 + r)/2)\) is the binary entropy in natural units. Bounding the intracell exchange operator via its ladder Gram matrices preserves the product \(p q\) of transverse radii up to a nonnegative remainder \(\sigma\) (absorbing \(4/\sqrt{m} + 4/m\)), while the residual logarithmic correction from multiplet counting is at most \(4\log(m + 1)\). Matching against a product of real two-level mixed states gives the finite-cell quantum variational bound: for any two fields \(h, k\),
\begin{equation}\label{eq:quantum-cell}
  0 \le \E_h\bigl[\sigma + f_k - \min_{\mathcal D^2} f_k\bigr]
  \le \frac{4}{\sqrt{m}} + \frac{4}{m} + \frac{8}{c\sqrt{m}} + 4\abs{h - k},
\end{equation}
establishing \(\lim_{m \to \infty} (c m)^{-1} \log Z_m^{\mathrm{sp}}(h) = \Delta - \min_{\mathcal D^2} f_h\) and concentrating finite-cell expectations onto the exact minimizing set of~\eqref{eq:two-disk-fe}.

A subtle geometric step is required to exclude asymmetric transverse minimizers (a putative third phase with \(p, q > 0\) and \(p \ne q\)) at finite \(c\).

\begin{proposition}[Single-cell phase boundary]\label{prop:cell-selection}
For every \(c \ge 10^6\), there exist a unique radius \(R_\ast \in (1023/1024, 1)\) solving \(R_\ast = \tanh(c R_\ast)\), a unique crossing field \(H \in (h_c, h_c + 4/c)\) with \(H < \bar{h}\), and an axial branch \(h \mapsto (p_1(h), p_2(h))\) on \([0, \bar{h}]\) solving \(p_1(h) = \tanh[c(h - \Delta p_2(h))] \in [1023/1024, 1]\) and \(p_2(h) = \tanh[c(h - \Delta p_1(h))] \in [-1, -1023/1024]\), such that:
\begin{enumerate}
  \item For every \(h \in [0, \bar{h}]\), the symmetric transverse state \(L_h = (v_h, \rho_h)\) with \(v_h = h/(\Delta + 1)\) and \(\rho_h = \sqrt{R_\ast^2 - v_h^2}\) satisfies \(\rho_h > 1/3\), and \((A, B') \in \mathcal D^2\) minimizes \(f_h\) if and only if
  \begin{equation}\label{eq:min-classify}
    \bigl(h \le H \text{ and } \{A, B'\} = \{(p_1(h), 0), (p_2(h), 0)\}\bigr)
    \quad\text{or}\quad
    \bigl(h \ge H \text{ and } A = B' = L_h\bigr).
  \end{equation}
  \item Writing \(z = (p_1(H) + p_2(H))/2\), \(w_C = (p_1(H) - p_2(H))/2\), \(v = v_H\), and \(\rho = \rho_H\), the optimized checkerboard and pairing free energies \(f^{\mathrm{CDW}}(h) = f_h((p_1(h), 0), (p_2(h), 0))\) and \(f^{\mathrm{pair}}(h) = f_h(L_h, L_h)\) satisfy \(f^{\mathrm{CDW}}(H) = f^{\mathrm{pair}}(H)\), \((f^{\mathrm{CDW}})'(H) = -2z\), \((f^{\mathrm{pair}})'(H) = -2v\), and~\eqref{eq:ref-bounds}.
  \item Defining the leading logarithmic intercell bond weights \(L_C = 2 c \Delta (1 - z^2 + w_C^2)\), \(L_S = 2 c \Delta (1 - v^2) + K_0\) with \(K_0 = 2 c \rho^2\), and the mixed-bond logarithmic weight \(L_{CS} = 2 c \Delta (1 - z v)\), the mixed-interface and opposite-checkerboard bond deficits obey
  \begin{equation}\label{eq:bond-penalties}
  \begin{gathered}
    K_0 > \frac{c}{5},
    \qquad
    4 c \Delta w_C^2 \ge K_0, \\
    P_{CS} = \frac{L_C + L_S}{2} - L_{CS} = c\bigl[\Delta\bigl(w_C^2 - (v - z)^2\bigr) + \rho^2\bigr] \ge 2 K_0.
  \end{gathered}
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
Minimizing~\eqref{eq:two-disk-fe} over \(A\) at fixed \(B'\) aligns \(A\) with the effective field \((h - \Delta y, q)\) and sets its length to \(\tanh(c \abs{(h - \Delta y, q)})\). Comparison with the axial endpoints bounds both field magnitudes below by \(1/64\), forcing \(\abs{A}, \abs{B'} > 1023/1024\). If \(p q = 0\), stationarity forces \(p = q = 0\) and places \((x, y)\) in the contractive axial corner. Suppose instead that an asymmetric transverse minimum exists with \(p, q > 0\) and ratio \(w = \abs{(h - \Delta y, q)} / \abs{A} > 1\) (after exchanging sublattices if needed). Then the second ratio is \(1/w\) and \(q = w p\). For \(y_0 > 4\), invert \(y(X) = X / \tanh X\) on \(X > 0\) and set \(T(y_0) = X(y_0)^2\), \(R(y_0) = \tanh X(y_0)\). With \(a_0 = c w > 4\) and \(b_0 = c / w > 4\), stationarity yields \(r = R(a_0)\), \(s = R(b_0)\), and
\begin{equation}\label{eq:radial-inversion}
  Z = \frac{h^2}{\Delta^2 - 1} = H_0(w) \coloneqq \frac{b_0 T(a_0) - a_0 T(b_0)}{c^2(a_0 - b_0)},
  \qquad
  Z > r^2 > s^2.
\end{equation}
Direct differentiation of \(y(X) = X/\tanh X\) for \(X > 3\) gives \(y' > 0\) and \(X y''' + 3 y'' < 0\), whence
\begin{equation}\label{eq:T-third-deriv}
  T'''(y) = \frac{2\bigl[3 X (y'')^2 - y'(X y''' + 3 y'')\bigr]}{(y')^5} > 0.
\end{equation}
Thus \(T'\) is strictly convex, and a strict trapezoid bound on the divided difference proves \(H_0'(w) > 0\). Varying \(w'\) slightly above \(w\) with \(r' = R(c w')\), \(s' = R(c/w')\), \(\kappa = \sqrt{(Z - (s')^2)/(Z - (r')^2)}\), \(x' = h(\Delta - 1/\kappa)/(\Delta^2 - 1)\), \(y' = h(\Delta - \kappa)/(\Delta^2 - 1)\), \(p' = \sqrt{(r')^2 - (x')^2}\), and \(q' = \kappa p'\) produces an admissible curve in \(\mathcal D^2\) whose free energy is bounded above via AM--GM by \(-\Delta Z + \Phi(w')\), where \(\Phi(w') = \half[w'(Z - (r')^2) + (Z - (s')^2)/w'] - [S(r') + S(s')]/c\), agreeing at \(w' = w\) with \(\Phi'(w') = ((w')^2 - 1)(Z - H_0(w')) / (2 (w')^2) < 0\) for \(w' > w\). This contradicts minimality, ruling out all third branches. Comparing the remaining two branches yields the unique crossing \(H\), the envelope derivatives \(-2z\) and \(-2v\), and~\eqref{eq:bond-penalties}.
\end{proof}

At the crossing \(H\), define piecewise-linear cell selection weights \(P_+(u) = \min(1, \max(0, 4u - 2))\) in the staggered cell charge \(u\), \(P_-(u) = P_+(-u)\), and \(P_S = 1 - P_+ - P_-\). By~\eqref{eq:quantum-cell} and continuity in \(h\), for each sufficiently large finite \(m\) there exists a finite-cell balance center \(h_d(m) \to H\) at which the isolated-cell spin weights satisfy
\begin{equation}\label{eq:balance-weights}
  \pi_+ = \pi_- = \frac{1}{2 + r_{\mathrm{bal}}},
  \qquad
  \pi_S = \frac{r_{\mathrm{bal}}}{2 + r_{\mathrm{bal}}},
  \qquad
  r_{\mathrm{bal}} = \exp\bigl[d(L_C - L_S)\bigr],
\end{equation}
compensating the \(d\) intercell bonds per cell. Shifting the field by \(\ell / (c m q_\ast)\) with \(q_\ast = 2(v - z) > 0\) inserts \(\exp[\ell Q_{\mathrm{cell}} / (m q_\ast)]\) inside the thermal trace; extracting the reference values \(2z\) (checkerboard) and \(2v\) (pairing) factors out \(\exp(2 z \ell / q_\ast)\) from all three branches and an additional \(\ee^\ell\) from the pairing branch, leaving a residual cell-charge insertion absorbed into the finite-cell trace.

\section{The Pressure Corner from Signed Electronic Traces}\label{sec:corner}

\subsection{Exact angular representation}\label{subsec:corner-angular}

To analyze the full microscopic grand-canonical trace right through the transition without discarding fermion signs or assuming an effective spin Hamiltonian, fix the finite-cell balance center \(h_d(m)\) and weights \(\pi_a\) (\(a \in \{+, -, S\}\)) from~\eqref{eq:balance-weights}. Set \(q_+ = q_- = 2z\), \(q_S = 2v\), and \(b_0 = \ee^{-2}\rho/2\). Inside each cell \(x \in \Lambda_L\), define the zero-harmonic charge-selection operators in terms of \(y = C_x / w_C\) by
\begin{equation}\label{eq:zero-harmonics}
  M_S = \bigl\lvert 1 - \abs{y} \bigr\rvert,
  \qquad
  M_\pm = \frac{1 - M_S \pm y}{2},
\end{equation}
so that \(M_+ + M_- + M_S = 1\) and \(M_+ - M_- = C_x / w_C\) identically (even for \(\abs{y} > 1\), where \(M_+\) or \(M_-\) may take negative values). Put \(B_{a, 0} = M_a\); for nonzero integers \(1 \le n \le 2m\), set \(B_{S, -n} = (D_x / b_0)^n\) and \(B_{S, n} = B_{S, -n}^\dagger\), with all other nonzero harmonics vanishing. Because each site can flip from doubly occupied to empty at most once in a monomial, powers above \(2m\) vanish identically, and the finite-cutoff compression of \((D_x)^n\) retains the unrestricted oscillator overlap on every affected site.

At rescaled field shift \(u = \ell / q_\ast\), introduce on each cell \(x\) the operator insertion
\begin{equation}\label{eq:cell-insertion}
  F_{a, \theta}(x)
  = \frac{\exp\bigl[u(Q_x^{\mathrm{tot}}/m - q_a)\bigr]}{Z_m^{\mathrm{sp}}(h_d(m))\,\pi_a}
    \sum_{n = -2m}^{2m} \ee^{\ii n \theta} B_{a, n}(x),
  \qquad
  Q_x^{\mathrm{tot}} = \sum_{i \in x} Q_i,
\end{equation}
where the cell-charge exponential acts on the left. Individual cell charges \(Q_x^{\mathrm{tot}}\) are not conserved by intercell hopping; global conservation of the total charge \(Q = \sum_{x \in \Lambda_L} Q_x^{\mathrm{tot}}\) enters once the cell factors are combined across the torus. Let \(\theta_x\) range over a uniform grid of \(2N\) angles with \(N > 2(m + 1)\), and let \(T(a, \theta)\) denote the finite-cutoff electronic trace at \(h_d(m)\) with the product \(\prod_{x \in \Lambda_L} F_{a_x, \theta_x}(x)\). Summing over the \(2N\)-point grid annihilates all nonzero harmonics while summing over \(a_x \in \{+, -, S\}\) restores \(\exp(u Q / m)\), giving the exact finite-volume identity at every cutoff \(K\):
\begin{equation}\label{eq:exact-angular}
  Z_{L, K}(\lambda h)
  = \sum_{a, \theta} T(a, \theta)
    \prod_{x \in \Lambda_L} \frac{Z_m^{\mathrm{sp}}(h_d(m))\,\pi_{a_x} \exp(u q_{a_x})}{2N},
  \qquad
  h = h_d(m) + \frac{\ell}{c m q_\ast}.
\end{equation}
Since \(N > 2(m + 1)\) may be chosen arbitrarily large at fixed \((m, t, K, L)\), the discrete sum matches continuous angular integration for all low-degree observables.

On any bounded graph of cells with both ordinary intercell links and reflected links (needed for cut norms below), two-hop paths starting and ending in the atomic ground space must traverse the same bond twice because the two singly occupied intermediate sites uniquely identify that bond. Because intercell bonds couple matched orbital indices \(j\), summing over orbital pairs decomposes as
\begin{equation}\label{eq:matched-labels}
  \frac{1}{m} \sum_{j, j' = 1}^m w_{jj'} f_{jj'} g_{jj'}
  = \E_j\bigl[w_{jj} f_{jj} g_{jj}\bigr]
    + \E_{j \ne j'}\bigl[w_{jj'} (\sqrt{m - 1}\, f_{jj'})(\sqrt{m - 1}\, g_{jj'})\bigr],
\end{equation}
where the distinct-index term vanishes upon projection through the atomic resolvent. For \(k\) effective intercell bond insertions, independently sampling one orbital index per insertion (shared by its two endpoints) gives a collision probability between insertions of at most \(\binom{k}{2}/m\), so permutation invariance inside the \emph{isolated} cell forces finite-graph moments to factor into static isolated-cell moments. Inside each cell, bounding the thermal double commutator \(\Tr[\ee^{-H'} [A^\dagger, [H', A]]] \le 32 \tau Z'\) for sublattice averages \(A\) and applying complex strip interpolation moves fixed-length operator lists past positive imaginary-time gaps, proving that on any finite family of bounded graphs, compact shift ranges, and arbitrary angles,
\begin{equation}\label{eq:bounded-graph-limit}
  T(a, \theta) \longrightarrow \exp\Bigl(\sum_e L_e\Bigr)
\end{equation}
uniformly for sufficiently large \(m\), and then jointly for sufficiently small \(t > 0\) and sufficiently large \(K\) (while retaining the physical \(K \to \infty\) before \(L \to \infty\) order on each fixed torus). Here a unit physical link between endpoint states \((z_\gamma, r_\gamma, \theta)\) and \((z'_\gamma, r'_\gamma, \theta')\) has logarithmic bond weight
\begin{equation}\label{eq:link-score}
  L_e = c \sum_{\gamma \in \{A, B\}}
    \Bigl[\Delta\bigl(1 - z_\gamma z'_{\bar\gamma}\bigr)
      + r_\gamma r'_{\bar\gamma} \cos(\theta - \theta')\Bigr],
\end{equation}
with \(\bar A = B\), \(\bar B = A\). In particular, an \(SS\) link incurs loss \(K_0(1 - \cos(\theta - \theta'))\) relative to its maximum \(L_S\).

\subsection{Oblique cuts on odd-period tori}\label{subsec:corner-seam}

To upgrade~\eqref{eq:bounded-graph-limit} to volume-uniform cluster bounds on \emph{every} integer period \(L \ge 600\) (including odd \(L\)), define for each subset \(A \subseteq \Lambda_L\) the decoupled-boundary trace \(T(A, Y(A))\) in which all endpoints inside \(A\) remain identified while every endpoint outside \(A\) of a bond in \(Y(A)\) (the bonds meeting \(A\)) is replaced by a separate external copy carrying its full original local insertion data (phase label, angle, field shift, and operator insertion). Normalizing by \(D_e = T(\varnothing, \{e\})\) on external bonds and \(\ee^{-L_e}\) on bonds anchored in \(A\),
\begin{equation}\label{eq:cluster-f}
  f(A) = T\bigl(A, Y(A)\bigr)
    \prod_{\substack{e \in Y(A)\\ \mathrm{src}(e) \in A}} \ee^{-L_e}
    \prod_{\substack{e \in Y(A)\\ \mathrm{src}(e) \notin A}} D_e^{-1},
\end{equation}
satisfies \(f(\varnothing) = 1\), \(f(\Lambda_L) = T(a, \theta) \ee^{-\sum_e L_e}\), and exact factorization across separated subsets even when they share a split neighbor. Define the M\"obius-inverted cluster weights \(w(C) = \sum_{A \subseteq C} (-1)^{\abs{C} - \abs{A}} f(A)\).

Although the underlying electronic graph \(G_{d, m, L}\) is bipartite at every \(L\), the \emph{cell} torus \(\Lambda_L\) is not bipartite when \(L\) is odd. Naive coordinate-sum parity leaves same-parity squares crossing two periodic wrap boundaries, obstructing the removal of arbitrary real bond phases by a gauge transformation in Section~\ref{sec:pairing}. Instead, for \(L \ge 600\) and shifts \(s \in \{0, 1, 2, 3, 4, 5\}\), assign each cell \(x \in \Lambda_L\) the parity of the oblique height representative in \(\{0, \dots, L - 1\}\):
\begin{equation}\label{eq:oblique-height}
  n_s(x) = (x_1 + 3 x_2 + 7 x_3 + 80 s) \bmod L
\end{equation}
(omitting \(7 x_3\) when \(d = 2\)). Every positive coordinate step changes \(n_s(x)\) by an odd integer \(j \in \{1, 3, 7\}\) modulo \(L\). On even \(L\), no same-parity edges exist. On odd \(L\), a same-parity edge can occur only across the periodic wrap boundary from \(L - k\) to \(j - k\) (\(1 \le k \le j\)), and the nontrivial connected components of the resulting same-parity height graph are three disjoint trees of sizes \(8\), \(4\), and \(2\) in three dimensions (at most \(4\) in two dimensions); see Figure~\ref{fig:cell-seam}(b). Because each coordinate step lifts uniquely from a cell of its starting height, every same-parity component on \(\Lambda_L\) is a tree of at most \(8\) cells whose vertices connect to a chosen root by paths of length at most \(3\). Consequently, \emph{any} real bond phase on the same-parity wrap bonds can be gauged to zero without assuming zero flux.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (8.50,5.75);

  \fill[cdwfill!80] (1.10,0.95) rectangle (8.046,5.75);
  \fill[pairfill!95] (8.046,0.95) rectangle (8.080,5.75);

  \draw[accentplum,densely dashed,line width=0.85pt] (8.046,0.95) -- (8.046,5.75);
  \draw[midgray,densely dotted,line width=0.55pt] (8.080,0.95) -- (8.080,5.75);

  \draw[cdwamber,line width=1.45pt] (1.100,1.413) -- (8.080,1.413);
  \draw[cdwamber!65,densely dotted,line width=1.15pt] (8.080,1.413) -- (8.310,1.413);

  \draw[pairblue,dash dot,line width=1.40pt]
    (1.100,5.064) -- (1.290,5.062) -- (1.479,5.053) -- (1.669,5.040) --
    (1.859,5.021) -- (2.049,4.996) -- (2.238,4.966) -- (2.428,4.931) --
    (2.618,4.890) -- (2.808,4.844) -- (2.997,4.792) -- (3.187,4.735) --
    (3.377,4.672) -- (3.567,4.604) -- (3.756,4.530) -- (3.946,4.451) --
    (4.136,4.367) -- (4.326,4.277) -- (4.515,4.182) -- (4.705,4.081) --
    (4.895,3.974) -- (5.085,3.863) -- (5.274,3.746) -- (5.464,3.623) --
    (5.654,3.495) -- (5.844,3.361) -- (6.033,3.222) -- (6.223,3.078) --
    (6.413,2.928) -- (6.603,2.773) -- (6.792,2.612) -- (6.982,2.446) --
    (7.172,2.274) -- (7.362,2.097) -- (7.551,1.915) -- (7.741,1.727) --
    (7.931,1.533) -- (8.046,1.413) -- (8.080,1.377);
  \draw[pairblue!65,densely dotted,line width=1.15pt]
    (8.080,1.377) -- (8.121,1.334) -- (8.310,1.130);

  \fill[accentplum] (8.046,1.413) circle (2.4pt);

  \node[anchor=east,font=\scriptsize,text=accentplum,align=right] at (6.68,2.22)
    {Crossing \(h_c = \sqrt{\Delta^2 - 1}\)\\[-0.5pt]Slope jump \(2 h_c / (\Delta + 1)\)};
  \draw[accentplum,line width=0.55pt,->] (6.72,2.08) -- (7.94,1.47);

  \node[anchor=west,font=\scriptsize,text=cdwamber] at (1.30,1.68)
    {Axial CDW: \(-\Delta\)};
  \node[anchor=north east,font=\scriptsize,text=pairblue,align=right] at (7.88,5.48)
    {Transverse pair:\\[-0.5pt]\(-1 - h^2 / (\Delta + 1)\)};

  \draw[cdwamber,line width=1.45pt] (1.35,3.78) -- (1.88,3.78);
  \node[anchor=west,font=\scriptsize] at (1.96,3.78) {Axial CDW states};
  \draw[pairblue,dash dot,line width=1.40pt] (1.35,3.32) -- (1.88,3.32);
  \node[anchor=west,font=\scriptsize] at (1.96,3.32) {Symmetric pairing};

  \node[anchor=north west,inner sep=1.5pt,font=\footnotesize\bfseries] at (1.16,5.71) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (8.50,5.75);

\foreach \tx in {1.100, 2.997, 4.895, 6.792, 8.046} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.75) -- (\tx,5.62);
}
\foreach \tx in {2.049, 3.946, 5.844, 7.741} {
  \draw[black,line width=0.4pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.4pt] (\tx,5.75) -- (\tx,5.68);
}
\node[below=2pt,font=\scriptsize] at (1.100,0.95) {\(0\)};
\node[below=2pt,font=\scriptsize] at (2.997,0.95) {\(2\)};
\node[below=2pt,font=\scriptsize] at (4.895,0.95) {\(4\)};
\node[below=2pt,font=\scriptsize] at (6.792,0.95) {\(6\)};
\node[below=2pt,font=\scriptsize,text=accentplum] at (8.046,0.95) {\(h_c\)};
\node[font=\footnotesize] at (4.80,0.22) {Dimensionless field \(h\)};

\foreach \ty/\lbl in {1.064/{-8}, 2.207/{-6}, 3.350/{-4}, 4.493/{-2}, 5.636/{0}} {
  \draw[black,line width=0.6pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.6pt] (8.50,\ty) -- (8.37,\ty);
  \node[left=2pt,font=\scriptsize] at (1.10,\ty) {\(\lbl\)};
}
\foreach \ty in {1.636, 2.779, 3.921, 5.064} {
  \draw[black,line width=0.4pt] (1.10,\ty) -- (1.17,\ty);
  \draw[black,line width=0.4pt] (8.50,\ty) -- (8.43,\ty);
}
\node[rotate=90,font=\footnotesize] at (0.32,3.35) {Single-cell free energy \(f_h\)};

\node[anchor=north west,inner sep=1.5pt,font=\footnotesize\bfseries] at (9.02,5.71) {(b)};

\fill[pairfill!60,rounded corners=6pt] (10.22,2.52) rectangle (14.48,4.35);

\draw[midgray,densely dotted,line width=0.8pt] (12.35,1.25) -- (12.35,5.15);
\node[font=\scriptsize,text=subgray] at (10.95,5.32) {Upper side (\(L - k\))};
\node[font=\scriptsize,text=subgray] at (13.85,5.32) {Lower side (\(n\))};

\draw[pairblue,line width=1.35pt,->] (10.98,4.00) -- (13.71,4.00);
\draw[cdwamber,densely dashed,line width=1.15pt,->] (10.97,2.90) -- (13.72,3.95);
\draw[cdwamber,densely dashed,line width=1.15pt,->] (10.97,3.95) -- (13.72,2.90);
\draw[accentplum,dash dot,line width=1.05pt,->] (10.98,4.81) -- (13.72,4.05);
\draw[accentplum,dash dot,line width=1.05pt,->] (10.98,4.05) -- (13.72,4.81);
\draw[accentplum,dash dot,line width=1.05pt,->] (10.97,2.80) -- (13.72,1.75);
\draw[accentplum,dash dot,line width=1.05pt,->] (10.97,1.75) -- (13.72,2.80);

\foreach \y/\lbl in {4.85/{-7}, 4.00/{-1}, 2.85/{-3}, 1.70/{-5}} {
  \draw[black,fill=white,line width=0.95pt] (10.85,\y) circle (3.0pt);
  \node[left=4pt,font=\scriptsize] at (10.78,\y) {\(\lbl\)};
}
\foreach \y/\lbl in {4.85/{6}, 4.00/{0}, 2.85/{2}, 1.70/{4}} {
  \fill[black] (13.85,\y) circle (3.0pt);
  \node[right=4pt,font=\scriptsize] at (13.92,\y) {\(\lbl\)};
}

\draw[pairblue,line width=1.35pt] (9.60,1.02) -- (10.05,1.02);
\node[anchor=west,font=\scriptsize] at (10.09,1.02) {\(+1\)};
\draw[cdwamber,densely dashed,line width=1.15pt] (10.95,1.02) -- (11.40,1.02);
\node[anchor=west,font=\scriptsize] at (11.44,1.02) {\(+3\)};
\draw[accentplum,dash dot,line width=1.05pt] (12.30,1.02) -- (12.75,1.02);
\node[anchor=west,font=\scriptsize] at (12.79,1.02) {\(+7\) (3D)};
\fill[pairfill!80,draw=pairblue!60,line width=0.4pt] (10.15,0.52) rectangle (10.50,0.74);
\node[anchor=west,font=\scriptsize,text=pairblue] at (10.56,0.63) {shaded: 2D subtree (4 cells)};
\node[font=\scriptsize,text=subgray] at (12.35,0.16) {Same-parity bonds form a forest};
\end{tikzpicture}
\caption{Single-cell crossing and odd-period oblique cut geometry. (a)~Large-\(c\) limiting reference curves of the two-disk variational free energies \(f_h^{\mathrm{CDW}} \to -\Delta\) (solid amber) and \(f_h^{\mathrm{pair}} \to -1 - h^2/(\Delta + 1)\) (dash-dot blue) on \([0, \bar{h}]\) for \(\Delta = \ee^2 \approx 7.389\), crossing at \(h_c = \sqrt{\Delta^2 - 1} \approx 7.321\) with slope-discontinuity magnitude \(2 h_c / (\Delta + 1)\). At finite \(c \ge 10^6\) (Proposition~\ref{prop:cell-selection}), \(T'''(y) > 0\) strictly excludes asymmetric transverse minimizers across \([0, \bar{h}]\); pairing minimizes on \([H, \bar{h}]\) (with \(h_c < H < h_c + 4/c\)) and is the unique minimizing branch for \(h > H\). Shaded blue marks the limiting reference window \([h_c, \bar{h}]\) (\(\bar{h} = \Delta - 1/32 \approx 7.358\)), while dotted segments past \(\bar{h}\) show the algebraic continuations into the unproved white region. (b)~The largest nontrivial same-parity wrap-boundary component (8 cells in 3D, 4-cell shaded subtree in 2D) under the oblique height \(n_s(x) = (x_1 + 3 x_2 + 7 x_3 + 80 s) \bmod L\) on odd-period tori \(L \ge 600\); open circles denote upper-side heights \(L - k\) and filled circles lower-side heights \(n\). Because every same-parity component is a tree of at most 8 cells, arbitrary real bond phases on the same-parity wrap bonds can be gauged to zero.}
\label{fig:cell-seam}
\end{figure}

Call a cell \(x\) \emph{interior} for shift \(s\) if \(32 \le n_s(x) < L - 32\). Any given cell fails this condition for at most one shift \(s \in \{0, \dots, 5\}\); hence even after protecting a prescribed set \(U\) of at most four cells, at least two shifts remain, one of which leaves at least half of \(C \setminus U\) interior. Selecting a maximal collection of interior cells in \(C \setminus U\) with disjoint closed stars and retaining the larger parity class \(R\) yields \(\abs{C} \le 196\abs{R} + \abs{U}\). Moving the centers in \(R\) to the opposite half of the bipartition leaves internal bonds partitioned into disjoint stars around \(R\) and same-parity wrap-boundary trees (separated from \(R\) because boundary endpoints have height \(< 7\) or \(\ge L - 7\)).

Ordering all electronic sites on the first half before those on the second leaves even cell insertions invariant, and the sesquilinear trace pairing
\begin{equation}\label{eq:bank-pairing}
  \mathcal T(a, b)
  = \Tr\Bigl[(\overline{F_a} \otimes F_b) \exp\Bigl(\overline{H_a} \otimes \mathbf{1} + \mathbf{1} \otimes H_b + \sum_p \overline{A_{a, p}} \otimes A_{b, p}\Bigr)\Bigr]
\end{equation}
is positive semidefinite on formal linear combinations of half-system states (proved via Lie-product expansion into Gram terms). Applying Cauchy--Schwarz between the intact first half and the full signed alternating difference on the second half, and removing external Jordan--Wigner parity strings between doubled local clusters by diagonal parity conjugation, factorizes each squared norm into traces on uniformly bounded local cluster graphs obtained by splitting and doubling components of at most \(8\) cells. Because no center in \(R\) touches a boundary-crossing bond, the four combinations of the two independent choices of retaining or splitting each center across the two reflected copies of a doubled star converge to the same limit under~\eqref{eq:bounded-graph-limit}, driving their alternating sum arbitrarily close to zero. Choosing the finite-graph approximation error small enough against the fixed cluster-size bound yields, for every \(L \ge 600\) and every sufficiently large cutoff \(K\) (uniformly in \(L\), in \(K\) above the cutoff required by the finite-graph estimate, and in the angular grid),
\begin{equation}\label{eq:cluster-decay}
  \abs{w(C)} \le r_\ast^{\abs{C}},
  \qquad
  r_\ast = \half 10^{-12} \ee^{-c/20}.
\end{equation}
The same estimate extends to a complex neighborhood of the shift window, controlling shift derivatives by Schwarz's lemma.

\subsection{Contour estimates with freely integrated phases}\label{subsec:corner-ps}

Inclusion--exclusion \(f(A) = \sum_{C \subseteq A} w(C)\) and the deletion recursion \(f(A) = f(A \setminus \{i\}) + \sum_{C \ni i\text{ conn.}} w(C) f(A \setminus C^+)\) imply \(f(A)/f(A \setminus \{i\}) \in [1/2, 3/2]\) by induction, proving strict positivity of \(f(\Lambda_L)\) and producing translation-covariant local effective potentials \(E_i\) summing to \(\log f(\Lambda_L)\) with
\begin{equation}\label{eq:site-score-lip}
  \abs{E_i} \le 1,
  \qquad
  \Bigl\lvert \sum_{i \in D} E_i(\xi) - \sum_{i \in D} E_i(\xi') \Bigr\rvert \le \abs{\partial D}
\end{equation}
whenever configurations \(\xi, \xi'\) agree on \(D\), while field-shift increments change \(E_i\) by at most \(\delta_c = \ee^{-c/20}\) times the increment across \(\abs{\ell} \le A_c = 100(1 + 32 c)\). Splitting the logarithmic weights \(d L_{a_i}\) evenly over incident bonds cancels the \(\pi_{a_i}\) prefactors in~\eqref{eq:exact-angular}, leaving configuration weights proportional to
\begin{equation}\label{eq:angular-gibbs}
  \exp\Bigl\{\sum_{i \in \Lambda_L} \bigl[\ell\,\mathbf{1}_{\{a_i = S\}} + E_i\bigr] - \sum_e G_e\Bigr\},
  \qquad
  G_{ij} = \frac{L_{a_i} + L_{a_j}}{2} - L_{ij} \in [0, 32 c].
\end{equation}

Unlike discrete Pirogov--Sinai theory~\cite{pirogov1975,dff1996}, no boundary phase angle may be fixed across an interface because the pairing branch has continuous \(U(1)\) symmetry. Instead, for each phase label \(a \in \{+, -, S\}\), define the constrained angular pressure \(p_a(\ell)\) as the supremum of entropy plus expected log weight per cell over probability laws satisfying \(\Prb(a_i \ne a) \le \delta_c\) at every cell \(i\), with angles integrated freely. Testing optimizers at shifted fields bounds the slope deviation of \(p_a\) from \(\mathbf{1}_{\{a = S\}}\) by \(2\delta_c\), yielding a unique finite-volume crossing shift \(\ell_{L, K} \in [-A_c/2, A_c/2]\) where \(p_+ = p_- = p_S = p_0\).

At equality \(\ell = \ell_{L, K}\), replacing translated copies of a domain \(D\) by an independent copy of a trial marginal and averaging over two relative phase rotations separated by \(\pi\) assigns mean crossing penalty \(K_0\) whenever two \(S\) endpoints meet (regardless of initial angles) and \(0\) for matching axial states. Combined with~\eqref{eq:site-score-lip} and the entropy chain rule, every trial law obeying the \(a\)-constraint in \(D\) has regional free energy at most \(\abs{D} p_0 + T_a \abs{\partial D}\), with \(T_a = K_0 \mathbf{1}_{\{a = S\}} + 64 c \delta_c + 2\), while filling \(D\) against an exterior of phase label \(a\) achieves at least \(\abs{D} p_0 - T_a \abs{\partial D}\). Inducting simultaneously over all three phase labels on nonwrapping domains with fixed inner-boundary label (and free angles),~\eqref{eq:bond-penalties} implies that every distinct-label bond satisfies \(G_{ij} \ge T_{a_i} + T_{a_j} + c/10\) (comparing \(P_{CS} \ge 2 K_0\) against \(T_S + T_C = K_0 + 128 c \delta_c + 4\), and \(4 c \Delta w_C^2 \ge K_0\) against \(2 T_C = 128 c \delta_c + 4\)). Summing connected disagreement components yields contour suppression \(\ee^{-\kappa j}\) with \(\kappa = c/10\), closing the \(\delta_c\)-constraint induction and proving, for all \(\abs{\ell} \le A_c\),
\begin{equation}\label{eq:finite-free-corner}
  \bigl\lvert p_{\mathrm{free}}(\ell) - p_{\mathrm{free}}(\ell_{L, K}) - (\ell - \ell_{L, K})_+ \bigr\rvert
  \le 2\delta_c \abs{\ell - \ell_{L, K}} + \frac{C}{L}
  \qquad (\abs{\ell} \le A_c),
\end{equation}
with \(C\) independent of \(K\) (above the cutoff required by the finite-graph estimate) and \(L\).

Independently, packing \(\lfloor L/j \rfloor^d\) periodic boxes of side \(j \ge 3\) inside \(\Lambda_L\) (filling the remainder with empty sites in displaced vacua and correcting fermion order by parity conjugation) establishes the all-integer-period thermodynamic pressure limit
\begin{equation}\label{eq:bulk-limit}
  P(\mu) = \lim_{L \to \infty} P_L(\mu)
  = \sup_{j \ge 3}\Bigl(P_j(\mu) - \frac{32 d \abs{t}}{j}\Bigr),
\end{equation}
which is even and convex in \(\mu \in \R\). Extracting a subsequential limit of \(\ell_{L, K}\) as \(K \to \infty\) at fixed \(L\) and then passing to \(L \to \infty\) via~\eqref{eq:bulk-limit} produces a field shift \(\ell_\ast\) for the rescaled pressure \(p(\ell) = 2 m \beta P(\lambda h_d(m) + \ell/(\beta m q_\ast)) - 2 z \ell / q_\ast\) obeying
\begin{equation}\label{eq:infinite-corner}
  \bigl\lvert p(\ell) - p(\ell_\ast) - (\ell - \ell_\ast)_+ \bigr\rvert \le 2\delta_c \abs{\ell - \ell_\ast}
  \qquad (\abs{\ell} \le A_c).
\end{equation}
Setting \(h_{\mathrm{tr}} = h_d(m) + \ell_\ast / (c m q_\ast)\) and \(\mu_\ast = \lambda h_{\mathrm{tr}}\), convexity and~\eqref{eq:infinite-corner} immediately give the one-sided derivatives \(a - 1 = P'_-(\mu_\ast)\) and \(b - 1 = P'_+(\mu_\ast)\) satisfying~\eqref{eq:density-jump}, nondifferentiability at \(\mu_\ast\), and the jump-accuracy bound \(\abs{(b - a) - h_c / (\Delta + 1)} \le \mathrm{err}(c)\).

\subsection{Chemical potential across the density jump}\label{subsec:corner-pin}

For any \(s \in (a, b)\), convexity of \(P\) gives \(P(\mu) - (s - 1)\mu > P(\mu_\ast) - (s - 1)\mu_\ast\) for all \(\mu \ne \mu_\ast\). Bracketing nearby fields by fixed secants transfers convergence of \(P_L\) to the one-sided neighborhood density bounds (for every \(\varepsilon > 0\), every fixed \(\mu\) sufficiently close to \(\mu_\ast\) on the left or right, and all sufficiently large \(L\), \(n_L(\mu)\) lies within \(\varepsilon\) of \(a\) or \(b\)) and to the global eventual bounds \(n_L(\mu) < 1.001\) (\(\mu < \mu_\ast\)) and \(n_L(\mu) > 1.799\) (\(\mu > \mu_\ast\)). Given any nondegenerate compact subinterval \([p, q] \subset (a, b)\) (\(a < p < q < b\)), strict monotonicity \(n_L'(\mu) = \beta V \Var(Q/V) > 0\) (Theorem~\ref{thm:foundations}) and the mean value theorem show that the finite-volume inverse functions \(n_L^{-1}\) exist uniquely on \([p, q]\) and converge uniformly to \(\mu_\ast\), while \(n_L'(\mu)\) attains arbitrarily large values \(> R\) at points with \(n_L(\mu) \in (p, q)\). In particular, every \(s \in (a, b)\) uniquely locates \(\mu_\ast\) without any hypothesis on convergence of \(n_L(\mu_\ast)\). To exclude band saturation across \((h_{\mathrm{tr}}, \bar{h}]\), testing the finite-volume trace with the local map sending a doubly occupied site to an empty site at fixed displaced phonon number (whose commutator with \(H_{L, K}\) has norm at most \(32 D_0 t + 2\abs{\mu}\)) yields
\begin{equation}\label{eq:vacancy-bound}
  n_L(\lambda h) \le 2 - \frac{1}{1 + \Gamma + \ee^\Gamma},
  \qquad
  \Gamma = \beta(32 D_0 t + 2 \lambda \Delta),
\end{equation}
establishing a common saturation margin \(\delta > 0\) at all \(L \ge 3\).

Inside the central shift window \(\abs{\ell} \le A_c\), conditioning on a maximal violating set of bonds with prescribed ordered unequal endpoint labels and comparing two independent draws proves the periodic simultaneous disagreement bound
\begin{equation}\label{eq:periodic-disagreement}
  \Prb\bigl(\text{prescribed ordered mismatches on } U\bigr) \le \ee^{-\kappa \abs{U}},
  \qquad
  \Prb(a_i \ne a_j) \le \delta_c
\end{equation}
for every bond set \(U\) and every pair of cells \(i, j\), under periodic boundary conditions without fixed phase labels, at sufficiently large \(L \ge 600\) and sufficiently large \(K\) (for unspecified unequal endpoints on \(U\), summing over label pairs multiplies the bound by \(9^{\abs{U}}\)). At any fixed \(\ell \ne \ell_\ast\) in the central window where the dominant phase is favored by the eventual pressure comparison against the limiting crossing shift \(\ell_\ast\) (so that \(L \abs{\ell - \ell_\ast} \ge 1\) for sufficiently large \(L\)), comparing configuration weights against \(\ell_\ast\) bounds the minority-type count \(N_{\mathrm{min}}\) in expectation and exponential tail:
\begin{equation}\label{eq:minority-tail}
  \frac{\E_\ell N_{\mathrm{min}}}{\abs{\Lambda_L}} \le 5\delta_c,
  \qquad
  \Prb_\ell\bigl\{N_{\mathrm{min}} \ge (5\delta_c + s)\abs{\Lambda_L}\bigr\} \le \ee^{-s \abs{\ell - \ell_\ast} \abs{\Lambda_L}}
  \quad (s > 0).
\end{equation}
Finally, a compactness covering argument over the remaining parameter intervals extends the \emph{physical phase conclusions} of Sections~\ref{sec:checkerboard}--\ref{sec:pairing} from the narrow central shift window to all of \([0, h_{\mathrm{tr}})\) and \((h_{\mathrm{tr}}, \bar{h}]\) at one common choice of \((m, t, \beta)\): shifting the center of the three-label weights by finite offsets \(\xi\) covers bounded rescaled distances from \(h_{\mathrm{tr}}\), while at larger distances single-phase exterior representations (two axial states on the checkerboard side satisfying \(\Prb(a_i = S \text{ or } a_i \ne a_j) \le 1/100\), or a pure pairing representation on the pairing side where two auxiliary labels map to the same physical pairing state and only local cluster defects occur) replace~\eqref{eq:zero-harmonics} with zero change to the physical Hamiltonian, supplying separate exterior sparsity and phase-purity bounds tailored to each interval.

\section{The Checkerboard Phase}\label{sec:checkerboard}

\subsection{Long-range charge and lattice order}\label{subsec:cdw-order}

To read off electronic correlations from the angular weights~\eqref{eq:angular-gibbs}, resolve the signed cluster perturbation \(w(C)\) into a positive defect-set expansion: setting \(p_0 = \ee^{-50000}\) and inflating \(w(C)\) by \(p_0^{-\abs{C}}\), the deletion bound guarantees positivity of \(\sum_{C \subseteq A} p_0^{-\abs{C}} w(C)\), giving a positive law over defect subsets \(A \subseteq \Lambda_L\) whose joint probability satisfies \(\Prb(U \subseteq A) \le (3 p_0)^{\abs{U}}\) for every subset \(U\). Forming the graph of closed stars centered at defect or minority cells, combining~\eqref{eq:periodic-disagreement} and~\eqref{eq:minority-tail} in the central shift window (splitting boundary components into short covers of diameter \(O(j)\) and large or majority events controlled by~\eqref{eq:minority-tail}) together with the corresponding exterior sparsity and phase-purity bounds yields the uniform connectivity bound
\begin{equation}\label{eq:connectivity}
  \Prb\bigl(x \text{ connected to } y \text{ by stars centered at defect or minority cells}\bigr) \le 3 \ee^{-r(x, y)/4}
\end{equation}
at every fixed off-transition field \(h \in [0, h_{\mathrm{tr}}) \cup (h_{\mathrm{tr}}, \bar{h}]\), on all sufficiently large tori \(L \ge 600\) and all sufficiently large cutoffs \(K\) on each such torus.

Denote by \(C_{xy}^{(K)}\), \(G_{xy}^{(K)}\), and \(M_{ij}^{(K)}\) the finite-cutoff expectations at occupation cutoff \(K\) (whose \(K \to \infty\) limits are \(C_{xy}\), \(G_{xy}\), and \(M_{ij}\)). At distinct cells \(x \ne y\), writing \(\sigma(+) = +1\), \(\sigma(-) = -1\), and \(\sigma(S) = 0\), the first-harmonic and zero-mode structure of~\eqref{eq:cell-insertion} gives the exact finite-cutoff correlation identities
\begin{equation}\label{eq:exact-readout}
  C_{xy}^{(K)} = w_C^2\, \E[\sigma_x \sigma_y],
  \qquad
  G_{xy}^{(K)} = \Bigl(\frac{\ee^{-2} \rho}{2}\Bigr)^2 \E[\cos(\theta_x - \theta_y)]
\end{equation}
with \emph{no} projection onto atomic vacua (and corresponding axial/transverse scales in the exterior single-phase representations). On the checkerboard side \(0 \le h < h_{\mathrm{tr}}\), for sufficiently large \(L \ge 600\) and \(K\), the central disagreement and minority bounds~\eqref{eq:periodic-disagreement}--\eqref{eq:minority-tail} (together with the exterior bound \(\Prb(a_i = S \text{ or } a_i \ne a_j) \le 1/100\) away from the central window) force any two cells to share the same axial sign with high probability, yielding \(C_{xy}^{(K)} \ge 6/25\) (with the same-cell bound supplied by \(1 - 2\abs{1 - \abs{y}} \le y^2\) and Cauchy--Schwarz in the exterior), and hence \(C_{xy} \ge 6/25\) as \(K \to \infty\). Conversely, on any configuration where \(x\) and \(y\) lie in distinct components of stars centered at defect or minority cells, shifting all angles in the component of \(y\) by \(\pi\) preserves the angular weight while negating \(\cos(\theta_x - \theta_y)\). Thus only connected configurations contribute to \(G_{xy}^{(K)}\), and the squared prefactor \((\ee^{-2}\rho/2)^2 \le 1/3\) absorbs the factor \(3\) in~\eqref{eq:connectivity} to yield \(\abs{G_{xy}^{(K)}} \le \ee^{-r(x, y)/4}\) for all sufficiently large \(K\), passing to \(\abs{G_{xy}} \le \ee^{-r(x, y)/4}\) as \(K \to \infty\).

The checkerboard charge order drives a macroscopic staggered optical lattice distortion; for the dynamical Holstein model at positive temperature, Macris and Piguet~\cite[Sec.~3]{macrispiguet1999order} proved a general equivalence between charge and displacement long-range order at each wave vector. To establish an explicit lower bound here, write \(b_i = \tilde{b}_i - Q_i\) in the displaced oscillator basis, so that the global staggered displacement \(\mathcal X = V^{-1}\sum_i \eta_i (b_i + b_i^\dagger)\) satisfies
\begin{equation}\label{eq:disp-identity}
  \mathcal X = A + A^\dagger - 2\overline{C},
  \qquad
  A = \frac{1}{V} \sum_{i \in \mathcal V_L} \eta_i \tilde{b}_i,
  \qquad
  \overline{C} = \frac{1}{\abs{\Lambda_L}} \sum_{x \in \Lambda_L} C_x,
\end{equation}
at every finite cutoff \(K\). Because \(A\) commutes with \(\overline{C}\), expanding \(\norm{(\overline{C} - 2A) w}^2 \ge 0\) gives
\begin{equation}\label{eq:disp-lower}
  \norm{\mathcal X w}^2 \ge 2 \norm{\overline{C} w}^2 - 8 \norm{A w}^2,
  \qquad
  \norm{A w}^2 \le \frac{\langle w, E w \rangle}{V},
\end{equation}
where \(E\) is the nonnegative atomic energy. A thermal variational estimate bounds \(\langle E \rangle_L / V \le 4(8 D_0 t + \abs{\mu}) + 16/\beta \le 1/100\) for sufficiently small \(t\). Because \(\mathcal X\) is unbounded, cutoff convergence of \(\langle \mathcal X^2 \rangle_L\) is proved by first restricting to \(E \le R^2\) (with error controlled by a cutoff-uniform bound on \(\langle E^2 \rangle_L / R\) for \(\beta \ge 2\)), sending \(K \to \infty\), and then taking \(R \to \infty\). Substituting \(\langle \overline{C}^2 \rangle_L \ge 6/25\) into~\eqref{eq:disp-lower} proves \(\langle \mathcal X^2 \rangle_L \ge 2(6/25) - 8/100 = 2/5\) throughout \(0 \le h < h_{\mathrm{tr}}\).

\subsection{Pair correlations between individual sites}\label{subsec:cdw-sitewise}

Controlling cell averages \(G_{xy}\) does not immediately resolve individual microscopic sites \(i \in x\), \(j \in y\), because matched-index intercell bonds forbid permuting orbitals inside a single cell independently. To isolate an individual site \(i \in x\) without altering the Hamiltonian, modify the time-zero cell insertion \(F_{a, \theta}(x)\) by multiplying matrix entries whose down-electron occupation at site \(i\) changes between bra and ket by \(1 + t\), leaving all other entries unchanged. This modification is a linear combination of the original insertion and its conjugate by a diagonal sign; its perturbation to the finite-graph trace vanishes with \(t\), and deletion on the closed neighborhoods of the two altered cells bounds the modified defect-expansion weights by \(3^{14}\) times the unmodified weights.

For distinct cells \(x \ne y\) and sites \(i \in x\), \(j \in y\), writing \(J(i, j)\) for the finite-cutoff cosine numerator divided by the unmodified partition function with modifications at \(i\) and \(j\) (and a dash for omission), character projection gives the exact finite-cutoff four-term identity
\begin{equation}\label{eq:four-term-contrast}
  M_{ij}^{(K)}
  = \Bigl(\frac{2m}{t}\Bigr)^2 b_{\mathrm{el}}^2
    \bigl[J(i, j) - J(i, -) - J(-, j) + J(-, -)\bigr]
  \qquad (x \ne y),
\end{equation}
where \(b_{\mathrm{el}} = \ee^{-2} s_\perp / 2\) is the transverse scale of the selected representation (with \(s_\perp \le 1\)). Each difference extracts a factor \(t\) times the down-electron flip indicator at the chosen site. On configurations where \(x\) and \(y\) are disconnected in the graph of stars centered at defect or minority cells, a component half-turn cancels every term of~\eqref{eq:four-term-contrast} on the checkerboard side, while on the pairing side applying the same orbital permutation and sublattice exchange throughout the disconnected component containing \(y\) equates all site labels inside \(y\) (and similarly inside \(x\)) without ever permuting a single cell independently. Summing the connected remainder via~\eqref{eq:connectivity} and taking \(K \to \infty\) yields the sitewise constant \(A_{m, t} = 48 \cdot 3^{14} (2m/t)^2\), establishing \(\abs{M_{ij}} \le A_{m, t} \ee^{-r(x, y)/4}\) on the checkerboard side and~\eqref{eq:site-coherence} on the pairing side, whence \(\abs{M_{ij} - G_{xy}} \le A_{m, t} \ee^{-r(x, y)/4}\) on the pairing side.

\subsection{Vanishing phase stiffness}\label{subsec:cdw-stiffness}

To bound the Peierls curvature \(Q_L(F)\) on the checkerboard side, insert complex phases \(s (\mathbf e_e \pm \mathbf e_f)\) (\(\abs{s} \le 1/4\)) on any two cell bonds \(e, f\). Choosing the set \(U\) of at most four endpoints of \(e, f\) as protected cells in Section~\ref{subsec:corner-seam} ensures that all four endpoints remain interior and are never selected as decoupled center cells, so both source bonds cross the oblique cut. For a complex multiplier \(p = \ee^{\pm \ii q_e / 2}\) on a bond crossing the bipartition, splitting that bond channel into two copies with left multipliers \(\bar{p}, \sqrt{2 - \abs{p}^2}\) and right multipliers \(1, 0\) keeps every squared half-system norm real and bounded. On configurations where \(e\) and \(f\) lie in distinct components of stars centered at defect or minority cells, reversing angles and transposing the generator on the component of \(f\) flips the sign of the source on \(f\) while preserving total charge, canceling the mixed derivative. Applying Cauchy's derivative bound to the remaining connected contribution proves exponential decay of the mixed Hessian \(T_{ef} = -\partial_{F_e} \partial_{F_f} \log Z_{L, K}\vert_{F = 0}\): at each fixed \(h \in [0, h_{\mathrm{tr}})\), for all sufficiently large \(L \ge 600\) (satisfying \(L \abs{\ell - \ell_\ast} \ge 1\) in the central regime) and then all sufficiently large cutoffs \(K\) on each such torus,
\begin{equation}\label{eq:hessian-decay}
  \abs{T_{ef}} \le C_1 \ee^{-r(e, f)/4}
\end{equation}
with \(C_1 = C_1(h)\) independent of \(L\) and \(K\).

Because gauge conjugation by \(\exp(\ii \sum_x p_x Q_x^{\mathrm{tot}} / 2)\) leaves \(Z_{L, K}\) invariant, \(T \nabla p = 0\) for every scalar potential \(p\). Freezing \(F\) at the starting cell \(x_e\) of each row \(e\) and subtracting the gradient of a centered sawtooth linear potential \(p\) matches \(F_{x_e, a}\) up to \(u r(e, f)\) on non-boundary bonds, while across the antipodal wrap boundary (where the sawtooth increments by \(1 - L\) and \(L \le 4 r(e, f)\)) the mismatch satisfies \(\abs{F_j - (\nabla p)_j} \le u r(e, f) + L\). Multiplying by \(\ee^{-r(e, f)/4} \le \ee^{-L/32} \ee^{-r(e, f)/8}\) and using \(L \le 4 r(e, f)\) absorbs the wrap-boundary factor \(L\) into the exponential penalty \(4 \ee^{-L/32}\). Summing~\eqref{eq:hessian-decay} gives \(\abs{F^\top T F} \le C_2 L^d (u + 4\ee^{-L/32})\) for every bond field with \(\abs{F_e} \le 1\) and Lipschitz constant \(u\). For a fixed polarization \(P\) (\(\abs{P_a} \le 1\)) and scalar envelope \(f\) (\(\abs{f_x} \le 1\), Lipschitz constant \(u\)), symmetry \(T_{ef} = T_{fe}\) sharpens the error to quadratic order:
\begin{equation}\label{eq:polar-identity}
  (P f)^\top T (P f)
  = \sum_{e, j} P_e P_j T_{ej} \Bigl(f_e^2 - \half(f_j - f_e)^2\Bigr),
\end{equation}
where the first term reduces to the constant-field row estimate \(O(\ee^{-L/32})\) and the second term contributes \(O(u^2)\). Dividing by \(\beta\) and passing to \(K \to \infty\) via Theorem~\ref{thm:foundations}(2) proves vanishing winding stiffness (\(\Upsilon_{L, a} = Q_L(E_a)/L^d \to 0\)), vanishing normalized response on flat profiles, and the transverse-wave bound~\eqref{eq:cdw-waves}.

\section{The Pairing Phase}\label{sec:pairing}

On the pairing side \(h_{\mathrm{tr}} < h \le \bar{h}\), minority checkerboard cells are exponentially rare, yet controlling the continuous \(U(1)\) phase fluctuations requires proving positive stiffness in both dimensions, long-range order in three dimensions, and distance-dependent algebraic lower and upper bounds in two dimensions. Let \(K_{\mathrm{ang}} = 2 c s_\perp^2\) denote the leading angular coupling in the selected representation (\(s_\perp > 1/3\)), and set \(\alpha_0 = 1001/1000\) and \(k_0 = \alpha_0 K_{\mathrm{ang}}\).

\subsection{Positive Gaussian representation of the cosine weight}\label{subsec:pair-lift}

For fixed cell phase labels, gauge covariance expresses the microscopic trace as a function of the total bond phase \(F = A_{\mathrm{ext}} + \nabla\theta\), where \(A_{\mathrm{ext}}\) is the external Peierls field. Averaging the discrete \(2N\)-angle grid over arbitrary site offsets produces an exact continuous compact angular integral for both the partition function and the unit dipole insertion.

Switching from the source-dependent normalization~\eqref{eq:cluster-f} to a phase-retaining normalization, divide the decoupled-boundary trace \(T(A, Y(A); F)\) by \(\ee^{\sum_{e \in Y(A)} L_e(F_e)}\) on \emph{all} incident bonds and denote the resulting M\"obius-inverted cluster weights by \(w_F(C)\). Any real bond phase on the internal links of both stars and odd-period wrap-boundary trees (Figure~\ref{fig:cell-seam}(b)) is gauged to zero along root paths of length at most \(3\). To control second differences in arbitrary real directions without violating the cut gauge, introduce three pairwise disjoint oblique wrap bands \(B_0, B_1, B_2\). Holding the bond field real on one frozen band while extending analytically to the complex strip \(\abs{\im F_e} \le 1/2\) elsewhere (where \(w_F(C)\) obeys a strip bound), Schwarz's lemma yields at every real base field \(F\) and every real increment \(y\) vanishing on that frozen band with \(\norm{y}_\infty \le \rho_0\) (\(\rho_0 \ge 0\)) the bounds \(\abs{w_F(C)} \le \delta^{\abs{C}}\) and first and centered second differences at most \(\delta^{\abs{C}} \rho_0\) and \(\delta^{\abs{C}} \rho_0^2\). Decomposing an arbitrary real increment \(y\) (\(\norm{y}_\infty \le \rho_0\)) into its restrictions to \(B_0\), \(B_1\), and \((B_0 \cup B_1)^c\) ensures that any two parts vanish on a common frozen band; writing mixed increments via \(\Delta_v \Delta_u f(x) = [\Delta^{(2)}_{(u+v)/2} f - \Delta^{(2)}_{(u-v)/2} f](x + (u + v)/2)\) (where \(\Delta^{(2)}_z f(x) = f(x + z) + f(x - z) - 2 f(x)\)) telescopes into nine band-avoiding terms and proves the same regularity at real base fields with \(\varepsilon_0 = 18\delta\) in \emph{every} real direction.

Next, resolve \(Z_w(\Lambda_L) = \sum_{C \subseteq \Lambda_L} w_F(C)\) positively by setting \(w_+(C) = p^{\abs{C}} + w_F(C)\) and \(w_-(C) = -p^{\abs{C}}\) on connected nonempty sets:
\begin{equation}\label{eq:positive-Q}
  Z_w(\Lambda_L) = \sum_{Q \subseteq \Lambda_L} w_+(Q)\, Z_{w_-}(\Lambda_L \setminus Q^+),
\end{equation}
where \(Z_{w_-}\) is positive and angle-independent. Under the smallness conditions \(p > 0\), \(2p \le 10^{-12}\), \(0 < r_{\mathrm{def}} \le 1\), \(256 p \le 10^{-7} r_{\mathrm{def}}\), and \(\varepsilon_0 = 10^{-12} p\) (all satisfied by the selected cluster parameters), one obtains \(w_+(Q) > 0\) with joint defect probability \(\Prb(U \subseteq Q) \le r_{\mathrm{def}}^{\abs{U}}\). Because each single-electron hop has phase \(e^{\pm \ii F_e / 2}\), the exact cluster weights have period \(4\pi\) in \(F_e\); a naive termwise \(2\pi\) periodization would corrupt winding weights. On each connected component \(C\) of \(Q\), integrate \(F\) along paths of length at most \(\abs{C} + 1\) from a root to obtain a site gradient \(P_C F\), and define
\begin{equation}\label{eq:periodic-ext}
  q_C(F) = P_C F + \psi(F - P_C F),
  \qquad
  R_Q(F) = -\sum_{C\text{ comp.\ of } Q} \log\bigl(1 + p^{-\abs{C}} w_{q_C(F)}(C)\bigr),
\end{equation}
on bonds incident to \(C\) (and \(q_C(F) = 0\) elsewhere), where \(\psi\) is odd, \(2\pi\)-periodic, equal to \(x\) on \([0, \pi/4]\), quadratic \(x - (2/\pi)(x - \pi/4)^2\) on \([\pi/4, 3\pi/4]\), and \(\pi - x\) on \([3\pi/4, \pi]\). Shifting any bond by \(2\pi\Z\) shifts \(q_C\) on all bonds incident to \(C\) only by an integer site gradient in units of \(2\pi\) (leaving cluster weights invariant), while \(q_C(F) = F\) identically on all bonds incident to \(C\) whenever \(F = A_{\mathrm{ext}} + \nabla\theta\) with \(3(\abs{\Lambda_L} + 1)\norm{A_{\mathrm{ext}}} \le 1/2\), preserving the exact finite-volume second derivative at \(A_{\mathrm{ext}} = 0\).

Inside the inactive region \(X \setminus Q^+\) (where \(X\) is the set of checkerboard-labeled cells, empty in the pure pairing representation), insert auxiliary cosine bonds whose angular integral factors out identically, confining all missing bonds to a sparse set \(M\) of source sites covering those missing bonds and obeying \(\Prb(U \subseteq M) \le \ee^{-5000 s \abs{U}}\) with \(s = 10^9(\lceil\sqrt{c}\rceil + 1)\). On every active bond, with \(W(x) = 1 - \cos x\), \(\eta(x) = x - \sin(x)/\alpha_0\), and \(G(\eta(x)) = W(x) - \sin^2(x)/(2\alpha_0)\), completing the square yields the exact positive Gaussian representation
\begin{equation}\label{eq:cosine-lift}
  \ee^{-K_{\mathrm{ang}} W(x)}
  = \ee^{-C_{K_{\mathrm{ang}}}(x)} \sqrt{K_{\mathrm{ang}}}
    \int_{\R} \ee^{-K_{\mathrm{ang}} G(v) - k_0(x - v)^2/2}\, \dd v.
\end{equation}
Here \(C_{K_{\mathrm{ang}}}\) is even and \(2\pi\)-periodic with first and second differences bounded independently of \(K_{\mathrm{ang}}\). Splitting the integral into the central band \(\abs{v} \le a_0 = 10^{-6}\) (whose negative log weight \(U_0\) obeys \(\tfrac{63}{64} k_0 \rho_0^2 \le \Delta^{(2)}_{\rho_0} U_0(x) \le k_0 \rho_0^2\)) and rare displaced Gaussian centers (suppressed by \(\kappa_{\mathrm{rare}} \ee^{-K_{\mathrm{ang}} a_0^2}\) for a fixed prefactor \(\kappa_{\mathrm{rare}}\)), and partitioning \(\R\) into \(2\pi\Z\)-translates, expresses the angular weight as a positive sum over integer bond variables, central potentials, and rare displaced centers.

\subsection{Summation over defect signs at successive scales}\label{subsec:pair-stiff}

Fix the angle at one origin cell \(0 \in \Lambda_L\) and decompose any integer bond field \(u\) into a representative \(v\) of its plaquette vorticity, an integer winding-cut representative \(u_{\mathrm{cut}}(w)\) (\(w \in \Z^d\)), and an integer gradient \(\nabla n\) with \(n(0) = 0\): \(u = v + u_{\mathrm{cut}}(w) + \nabla n\). Integrating over all integer gradients \(\nabla n\) with \(n(0) = 0\) unfolds the site angles to \(\R^{\abs{\Lambda_L} - 1}\), after which a real gradient shift rewrites \(2\pi u_{\mathrm{cut}}(w) = W(w) + \nabla f\) in terms of the constant harmonic winding vector \(W(w) = 2\pi w / L\) (with \(\norm{W(w)}^2 = 4\pi^2 L^{d - 2}\abs{w}^2\)) and a real-valued potential \(f\).

For the admissible continuous, positive, integrable slice marginals constructed along a subspace \(I\) spanned by linearly independent gradient directions, matching cumulative distributions in one dimension and iterating proves the midpoint convexity inequality for the negative log marginal \(U'\) (writing \(d_U(Y, v) = U(Y + v) + U(Y - v) - 2 U(Y)\)):
\begin{equation}\label{eq:midpoint-ineq}
  \inf_{\substack{Y\text{ arbitrary}\\ u \in I}} d_U(Y, v + u)
  \le d_{U'}(x, v)
  \le \inf_{u \in I} \sup_Y d_U(Y, v + u).
\end{equation}
Plaquette circulations and displaced Gaussian center shifts (forming a bond field \(\Xi\)) are decomposed hierarchically into admissible cores of outer radius \(R_n = 2^{1024 n}\) (neutral in 2D, with compactly supported integer curl representatives \(u_{\mathrm{core}}\) built by iterated cyclic line summation and adjusted by subtracting a real gradient \(\nabla f_{\mathrm{core}}\) to form \(F = 2\pi u_{\mathrm{core}} - \nabla f_{\mathrm{core}}\), preserving the core curl, together with the restriction \(\Xi_{\mathrm{core}}\) of \(\Xi\) to bonds originating in the core, so that \(k_0(\norm{F} + \norm{\Xi_{\mathrm{core}}}) \le 2^n\), and separation \(> 4 R_n\) between the center of a rank-\(n\) core and all subsequent cores of rank \(\ge n\)), together with a possible residual defect set \(\mathcal{S}_{\mathrm{res}}\) (still neutral in 2D, remaining nonempty only when its scale \(R_k\) satisfies \(L \le 2 R_k + 1\) for \(k = \mathrm{rank}(\mathcal{S}_{\mathrm{res}}) > 0\)). Summing each admissible core over opposite signs \(\pm(F, \Xi_{\mathrm{core}})\) inductively from lowest to highest rank across \(6n\) concentric shells (growing by factor \(2^{36}\) per layer), discrete harmonic decay (summation by parts with \((16 r^2 - \sum_i x_i^2)_+^2\) shrinks harmonic energy by \(5/6\) per factor-4 box) combined with~\eqref{eq:midpoint-ineq} contracts the increment discrepancy between the two signs by \(2^{-6n}\). This keeps the post-elimination real energy uniformly convex with chord bounds between \(15 k_0 / 16\) and \(17 k_0 / 16\) on gradients, up to a non-gradient penalty localized to outermost defects and bounded via the minimal weighted closed-walk length \(T(x, A)\) from \(x\) visiting \(A\) (with step weight \(1 + \min\{n : \dist(y, z) \le 4 R_n\}\), obeying \(\sum_{A \ni x} \ee^{-4097 T(x, A)} \le 2\) and bounding nonneutral planar clusters via disjoint annuli using \(\min(r, (4r - \dist)_+)\)).

Restoring the auxiliary cosine bonds on \(X \setminus Q^+\) and comparing opposite external probes \(\pm a F\) at sufficiently small \(a\) (without differentiating an infinite defect series) gives, at each fixed \(h \in (h_{\mathrm{tr}}, \bar{h}]\), for all sufficiently large \(L \ge 600\) and all sufficiently large cutoffs \(K\) on each such torus, with \(\Pi\) the orthogonal projection off gradients,
\begin{equation}\label{eq:stiff-partition}
  \Bigl(1 + a^2 \frac{15 k_0}{32} \norm{\Pi F}^2\Bigr) Z_{L, K}(a F)
  \le \bigl(1 + 6 a^2 \norm{F}^2\bigr) Z_{L, K}(0).
\end{equation}
Thus \(-\partial_a^2 \log Z_{L, K}(a F)\vert_{a = 0} \ge (15 k_0 / 16)\norm{\Pi F}^2 - 12\norm{F}^2\). For any transverse profile \(F\) (\(\Pi F = F\)), our parameter choices ensure \(15 k_0 / 16 - 12 \ge c / 6\). Dividing by \(\beta = c / \lambda\) and taking \(K \to \infty\) via Theorem~\ref{thm:foundations}(2) proves \(Q_L(F) \ge (\lambda/6) I(F)\) for every transverse field \(F\) (including all winding fields and all transverse cosine waves \(F^{(a, b, j)}\)) in both \(d = 2\) and \(d = 3\).

\subsection{Three-dimensional off-diagonal long-range order}\label{subsec:pair-3d}

In three dimensions, spreading a unit point charge uniformly over dyadically doubled cubes (incurring \(\ell^2\) flow norm at most \(3 j^{-1/2}\) at side \(j\)), translating the largest cube, and reversing at the second endpoint yields a real flow \(f\) of norm \(\norm{f} \le 30\) reading the phase difference \(\theta_x - \theta_y\) against gradients. On the even post-elimination real marginal with lower curvature \(\lambda_0 = 15 k_0 / 16\), the midpoint inequality~\eqref{eq:midpoint-ineq} bounds the log moment-generating function by \(\norm{f}^2 / (2\lambda_0)\), controlling the zero-winding angular defect by \(3840 / k_0\) away from removed regions (together with the exponentially small weighted defect corrections near the endpoints). Nonzero winding sectors contribute an additive error of at most \(2 \ee^{7 - s}\), and inactive endpoints contribute at most twice their one-point probability, leaving \(\E[\cos(\theta_x - \theta_y)] \ge 1/2\) uniformly for all \(x \ne y\). By~\eqref{eq:exact-readout} and \(\rho > 1/3\), taking \(K \to \infty\) proves
\begin{equation}\label{eq:3d-odlro}
  G_{xy} \ge \frac{B}{2} \quad (x \ne y),
  \qquad
  \langle D^\dagger D \rangle_L \ge \frac{B}{4}
\end{equation}
(retaining the nonnegative diagonal \(G_{xx} \ge 0\)). Testing the positive semidefinite pair matrix \(M\) on the normalized constant vector over all \(V\) physical sites yields an eigenvalue at least \(V B / 4\), and the sitewise coherence bound~\eqref{eq:site-coherence} upgrades~\eqref{eq:3d-odlro} to \(M_{ij} \ge B / 4\) for all sites \(i \in x\), \(j \in y\) whenever \(r(x, y) \ge r_0\) for sufficiently large \(r_0\).

\subsection{Two-dimensional algebraic pairing}\label{subsec:pair-2d}

In two dimensions, the constructed Coulomb flow carries an \(O(\log r)\) norm upper bound, any fixed additive error overwhelms a power-law correlation at large separation, and nonzero winding sectors carry \(O(1)\) energy independently of \(L\). Set \(d_r = (1 + r)^{-1/1024}\). To obtain a distance-dependent lower bound, we propagate a \emph{relative} variance contraction across dyadic length scales \(s_n = 2^{1024 n}\).

First consider an environment whose residual defect set \(\mathcal{S}_{\mathrm{res}}\) is empty, and let \(P_j\) denote conditional averaging over nested gradient subspaces indexed by \(j\) under the post-elimination curvature profile with finite elastic bound. When a bounded continuous localized complex multiplier \(H\) admits, for every direction \(v\) in the ambient integration space, a compensating shift \(w\) with \(w - v\) in the \(P_j\)-integrated subspace, \(H(Y + w) = H(Y)\), and \(\norm{w}^2 \le \norm{\Pi_{j^\perp} v}^2 + \norm{v}^2 / 64\), comparing the conditional densities at \(Y \pm w\) and \(Y\) via~\eqref{eq:midpoint-ineq} yields the conditional variance contraction for \(\norm{q}^2 \le k_0 / 10000\):
\begin{equation}\label{eq:var-contract}
  \Var\bigl(P_j(\ee^{\ii \langle q, \cdot \rangle} H)\bigr) \le \frac{3}{5}\, \E\abs{H}^2.
\end{equation}
Constructing \(w\) uses a discrete square Poincar\'e bound and \(128\) harmonic-decay steps away from the two endpoints. Starting from the physical dipole times the multiplier obtained by summing over defect signs, define \(T_n\) inductively by averaging \(T_{n-1}\) over \emph{common translations} of both endpoints in the square of radius \(s_n\), and let \(M_n = P_n(\ee^{-\ii \langle q_n, \cdot \rangle} T_n)\) where \(q_n\) reads the difference of square averages of side \(s_n\) offset from the endpoints. Iterating~\eqref{eq:var-contract} while tracking a scaled translated average \(E_n(x)\) of a defect-proximity indicator that controls the root-mean-square approximation error (with spatial mean at most \(2^{-n} / 2048\)) maintains a localized approximating multiplier with real mean \(m_n \ge 2^{-n}\) and standard deviation at most \(m_n / 10\), whose discrepancy from the original multiplier is controlled by \(E_n\). Choosing the separation scale \(n \ge 0\) obeying \((n = 0 \lor 4^{150} s_n \le r)\) and \(r < 4^{150} s_{n+1}\) (handling \(n = 0\) directly without the lower separation hypothesis and \(n \ge 1\) via a gradient correction eliminating the winding field on the endpoint neighborhoods) gives
\begin{equation}\label{eq:relative-mean-l2}
  \re \E[T_n] \ge 0.9 m_n - b_{\mathrm{err}},
  \qquad
  \norm{P_n T_n}_2 \le 1.1 m_n + b_{\mathrm{err}},
  \qquad
  b_{\mathrm{err}} = E_n(x) + E_n(y).
\end{equation}
Thus both the real expectation and the \(L^2\) norm are controlled at the same scale \(m_n\).

To include all nonzero winding sectors \(w \in \Z^2 \setminus \{0\}\) when \(\mathcal{S}_{\mathrm{res}} = \varnothing\), in positive rank \(n \ge 1\) subtract a gradient so that the adjusted representative \(B'\) vanishes on both endpoint squares of radius \(16 s_n\) with \(\norm{B'}^2 \le (65/64)\norm{W(w)}^2\) (while at \(n = 0\) the direct estimate uses the unadjusted harmonic vector \(W(w)\)). Comparing the integrand shifted by \(B'\) against the geometric mean of the weights at \(0\) and \(2 B'\) via Cauchy--Schwarz bounds the absolute amplitude of sector \(w\) by \(\ee^{-4\norm{W(w)}^2} Z(0) (1.1 m_n + b_{\mathrm{err}})\). Since \(\norm{W(w)}^2 = 4\pi^2 \abs{w}^2\) in \(d = 2\), the Gaussian sum obeys \(\sum_{w \ne 0} \ee^{-4\norm{W(w)}^2} \le 1/100\), yielding a summed absolute nonzero-winding amplitude bound of \((Z(0)/100)(1.1 m_n + b_{\mathrm{err}})\). Combining this estimate with the zero-winding lower bound \(Z(0)(0.9 m_n - b_{\mathrm{err}})\), using \(2^{-n} \ge d_r\), and averaging over common translations produces a lower bound \(d_r / 4\) on environments with \(\mathcal{S}_{\mathrm{res}} = \varnothing\), while the separate weighted contribution of nonempty residual defect sets \(\mathcal{S}_{\mathrm{res}} \ne \varnothing\) (of rank \(k = \mathrm{rank}(\mathcal{S}_{\mathrm{res}}) > 0\), where \(L \le 2 R_k + 1\) and \(2^{8192 k} \ge 2(L + 1)\)) is absorbed into the \(d_r / 100\) error margin below. Finally, when removing the auxiliary cosine bonds inside \(C_0 = X \setminus Q^+\), if an endpoint lies in \(C_0\) and the two endpoints are disconnected in the inactive-star graph, rotating all angles in that component of \(C_0\) by \(\pi\) negates the cosine in both the completed and original weights, so disconnected configurations cancel identically. Only connected configurations can contribute up to \(2\), giving an additive error of at most \(2 \cdot 3 \ee^{-r/4} \le d_r / 20\) for \(r \ge 10^4\). By translation invariance of the exact electronic trace,
\begin{equation}\label{eq:2d-cos-lower}
  \E[\cos(\theta_x - \theta_y)] \ge \frac{d_r}{4} - \frac{d_r}{100} - \frac{2 d_r}{40} \ge \frac{d_r}{8}
  \qquad (r \ge 10^4),
\end{equation}
yielding \(G_{xy} \ge (B/8) d_r\) for \(r \ge 10^4\) and, via~\eqref{eq:site-coherence}, \(M_{ij} \ge (B/16) d_r\) for all \(r(x, y) \ge r_0\).

For the complementary two-dimensional Mermin--Wagner--Hohenberg upper bound~\cite{komatasaki1992,merminwagner1966,hohenberg1967}, following the complex-rotation method of McBryan and Spencer~\cite{mcbryanspencer1977} and its fermionic extension by Koma and Tasaki~\cite{komatasaki1992}, conjugate the finite-cutoff Hamiltonian \(H_{L, K}(\mu)\) on any 2D torus \(L \ge 3\) and at \emph{any} chemical potential \(\mu \in \R\) by \(\exp(\sum_i p_i Q_i)\) with the real cell-constant profile
\begin{equation}\label{eq:kt-profile}
  p_i = \nu \log\Bigl(1 + \min\bigl(r(x, \mathrm{cell}(i)),\; r(x, y)\bigr)\Bigr),
  \qquad
  \nu = \frac{1}{2 + 2048 \beta t m} > 0.
\end{equation}
Moving the conjugation across \(d_i^\dagger d_j\) extracts the factor \(\ee^{2(p_j - p_i)}\) while shifting each hopping bond by \(\cosh(p_i - p_j) - 1 \le (p_i - p_j)^2\) in the symmetric part controlling the trace norm. Counting at most \(8(s + 1)\) cells at separation \(s\) (each contributing \(4m\) outgoing intercell bonds) bounds \(\sum_{\{i, j\}} (p_i - p_j)^2 \le 128 m \nu^2 [1 + \log(1 + r(x, y))]\). Substituting~\eqref{eq:kt-profile} and taking \(K \to \infty\) proves \(\abs{M_{ij}} \le \ee^\nu (1 + r(x, y))^{-\nu}\) and \(\abs{G_{xy}} \le \ee^\nu (1 + r(x, y))^{-\nu}\) for all \(L \ge 3\) and all \(\mu \in \R\). Summing the shell envelope over all \(V\) sites bounds every absolute row sum of \(M\) by \(32 V \ee^\nu (1 + L)^{-\nu}\), establishing the operator inequality~\eqref{eq:2d-mermin-wagner} and ruling out macroscopic condensation in every uniform or nonuniform mode.

\section{Static Pair Susceptibility}\label{sec:susceptibility}

\subsection{Comparison with the equal-time structure factor}\label{subsec:susc-compare}

To relate the imaginary-time Kubo susceptibility~\eqref{eq:susceptibility} of the spatially uniform bare pair \(D = V^{-1}\sum_i d_i\) directly to the equal-time structure factor \(S_L = V \langle D^\dagger D \rangle_L\) without losing uniformity in \(L\) or \(K\), write \(F_K(s)\) for the finite-cutoff integrand \(\Tr(\ee^{-(1 - s)\beta H_{L, K}} D_K^\dagger \ee^{-s \beta H_{L, K}} D_K) / Z_{L, K}\) at \(s \in [0, 1]\). In an eigenbasis of \(H_{L, K}\) with Boltzmann probabilities \(p_a\) and energy differences \(g_{ab} = E_b - E_a\), each matrix element \(\abs{(D_K)_{ba}}^2\) carries weight \(p_a^{1 - s} p_b^s\).

For the upper bound, convexity of the exponential gives the chord inequality \(p_a^{1 - s} p_b^s \le (1 - s) p_a + s p_b\), whence
\begin{equation}\label{eq:kubo-chord}
  F_K(s) \le (1 - s) F_K(0) + s \langle D_K D_K^\dagger \rangle_{L, K}
  = F_K(0) - s \langle [D_K^\dagger, D_K] \rangle_{L, K}
  \le F_K(0) + \frac{2}{V},
\end{equation}
using \(\norm{[D_K^\dagger, D_K]} \le 2 / V\).

For the lower bound, write \(p_a^{1 - s} p_b^s\) both as \(p_a \ee^{-s \beta g_{ab}}\) and as \(p_b \ee^{(1 - s)\beta g_{ab}}\), apply the tangent inequality \(\ee^u \ge 1 + u\) to each, and form the convex combination with weights \(1 - s\) and \(s\):
\begin{equation}\label{eq:kubo-tangent-weight}
  p_a^{1 - s} p_b^s \ge p_a - s(p_a - p_b) - s(1 - s)\beta (p_a - p_b) g_{ab}.
\end{equation}
Summing over \((a, b)\) recovers the equal-time expectation minus a commutator and a thermal double commutator:
\begin{equation}\label{eq:kubo-tangent}
  F_K(s) \ge F_K(0) - s \langle [D_K^\dagger, D_K] \rangle_{L, K}
    - s(1 - s)\beta \langle [D_K^\dagger, [H_{L, K}, D_K]] \rangle_{L, K}.
\end{equation}
Controlling the double commutator uniformly in \(K\) requires exact displaced-oscillator recurrences for the single-site pair matrix \(P\) (retaining the unrestricted intermediate overlap~\eqref{eq:pair-overlap}). Writing \(\tilde{b}\) for the displaced lowering operator, \(\sigma = -1\) for annihilation (\(\sigma = +1\) for creation), and \(T_K\) for the projection onto levels \(\{0, \dots, K - 1\}\), the overlap recurrences give
\begin{equation}\label{eq:overlap-recurrence}
  [H_{\mathrm{atom}}, P] = 2\sigma(\tilde{b}^\dagger P + P \tilde{b}),
  \qquad
  \tilde{b} P = T_K(2\sigma P + P \tilde{b}),
\end{equation}
where the highest output row of \(\tilde{b} P\) vanishes. Hence \(\norm{\tilde{b} P v} \le 2\norm{v} + \norm{\tilde{b} v}\), so the atomic contribution to the double commutator on each site is bounded by \(12\norm{v}^2 + 4\norm{\tilde{b} v}^2\), controlled by the thermal atomic-energy bound \(\langle E \rangle / V \le 4(8 D_0 t + \abs{\mu}) + 16/\beta\). Because \(d_i\) is an even operator, it commutes with all Jordan--Wigner parity strings away from its site, so each of the \(V D_0 / 2\) hopping bonds contributes at most \(256 t / V^2\), and the chemical-potential term contributes at most \(4\abs{\mu}/V\). Combining all three pieces gives \(\langle [D_K^\dagger, [H_{L, K}, D_K]] \rangle_{L, K} \le C_\ast / V\) with
\begin{equation}\label{eq:C-star}
  C_\ast = 12 + 128 D_0 t + 4\abs{\mu} + 4\bigl[4(8 D_0 t + \abs{\mu}) + 16/\beta\bigr]
\end{equation}
independent of both \(K\) and \(L\).

At fixed \(L \ge 3\) and every \(s \in (0, 1)\), both heat times \((1 - s)\beta\) and \(s\beta\) are strictly positive, so Hilbert--Schmidt compression (Section~\ref{subsec:cell-fock}) proves \(F_K(s) \to \Phi_L(s)\), while the uniform bound \(\abs{F_K(s)} \le 2\) justifies passing \(K \to \infty\) inside the integral~\eqref{eq:susceptibility} by dominated convergence. Multiplying~\eqref{eq:kubo-chord} and~\eqref{eq:kubo-tangent} by \(V\) and integrating over \(s \in (0, 1)\) yields, for every \(L \ge 3\), every \(\mu \in \R\), and \(A_\ast = 2 + \beta C_\ast\),
\begin{equation}\label{eq:kubo-uniform}
  \abs{V \Phi_L(s) - S_L} \le A_\ast \quad (s \in (0, 1)),
  \qquad
  0 \le \chi_L \le \beta(S_L + 2),
  \qquad
  \abs{\chi_L - \beta S_L} \le \beta A_\ast.
\end{equation}

\subsection{Uniqueness of the transition field}\label{subsec:susc-unique}

On the checkerboard side \(0 \le h < h_{\mathrm{tr}}\), write \(r(x, y) = \max_{1 \le a \le d} r_a\) and \(q = 4d\). Then \(\ee^{-r/4} \le \prod_{a = 1}^d \ee^{-r_a / q}\), and telescoping \(\ee^{-j/q} \le q(\ee^{-(j-1)/q} - \ee^{-j/q})\) along each axis gives \(\sum_{y \in \Lambda_L} \ee^{-r(x, y)/4} \le (1 + 8d)^d\) at every period \(L\). Combining this geometric sum with the eventual checkerboard correlation bounds~\eqref{eq:cdw-order}, averaging over \(x\), and multiplying by \(2m\) yields \(S_L \le K_{d, m} = 2m(1 + 8d)^d\) eventually in \(L \ge 600\), and~\eqref{eq:kubo-uniform} immediately implies \(\chi_L \le \beta(K_{d, m} + 2)\). Similarly, combining \(\abs{M_{ij}} \le 1\) inside a single cell with~\eqref{eq:cdw-order} across distinct cells bounds every absolute row sum of \(M\) by \((1 + A_{m, t}) K_{d, m}\) eventually in \(L \ge 600\), proving~\eqref{eq:cdw-susc}.

On the pairing side \(h_{\mathrm{tr}} < h \le \bar{h}\), the growth of \(S_L\) distinguishes dimensions three and two while driving \(\chi_L \to \infty\) in both:
\begin{itemize}
  \item In \(d = 3\),~\eqref{eq:3d-odlro} gives \(S_L = V \langle D^\dagger D \rangle_L \ge V B / 4 \to \infty\). By~\eqref{eq:kubo-uniform}, \(\chi_L \to \infty\) and \(\chi_L / (\beta S_L) \to 1\), so eventually \(\chi_L \ge \half \beta S_L \ge \beta V B / 8\) (extensive scaling).
  \item In \(d = 2\), summing~\eqref{eq:2d-powerlaw} over all pairs \((x, y)\) with \(r(x, y) \ge 10^4\) and using the near-pair deficit bound \((B/8)(1 + L)^{-1/1024} - G_{xy} \le 2\) on all pairs with \(r < 10^4\) (at most \(8(r + 1)\) cells at separation \(r\)) yields
  \begin{equation}\label{eq:2d-S-growth}
    S_L = \frac{2m}{L^2} \sum_{x, y \in \Lambda_L} G_{xy}
    \ge 2m\Bigl[\frac{B}{8} L^2 (1 + L)^{-1/1024} - C_{\mathrm{near}}\Bigr] \longrightarrow \infty,
  \end{equation}
  where \(C_{\mathrm{near}} = 2 \sum_{r = 0}^{9999} 8(r + 1)\). Hence~\eqref{eq:kubo-uniform} gives \(\chi_L \to \infty\) and \(\chi_L / (\beta S_L) \to 1\). Simultaneously, the \(\mu\)-uniform upper bound~\eqref{eq:2d-mermin-wagner} yields
  \begin{equation}\label{eq:2d-subextensive}
    0 \le \frac{\chi_L}{\beta V} \le \frac{S_L + 2}{V} \le 32 \ee^\nu (1 + L)^{-\nu} + \frac{2}{V} \longrightarrow 0
  \end{equation}
  uniformly over \emph{all} \(\mu \in \R\), confirming subextensive divergence.
\end{itemize}

Finally, mutual exclusivity makes the transition point \(h_{\mathrm{tr}}\) unique under all three characterizations. No field \(k \in [0, \bar{h}]\) can satisfy both the checkerboard and pairing criteria, because the winding stiffness \(\Upsilon_{L, a}\) cannot simultaneously converge to \(0\) and remain at least \(\lambda / 6 > 0\); likewise, \(\chi_L\) cannot simultaneously remain bounded and diverge to \(+\infty\). If any field \(h' \in [0, \bar{h}]\) distinct from \(h_{\mathrm{tr}}\) separated the two regimes under either test, the midpoint \((h' + h_{\mathrm{tr}})/2\) would have to satisfy both incompatible regimes. Together with the unique transition chemical potential determined by every density in \((a, b)\) in Section~\ref{subsec:corner-pin}, all three criteria identify the identical transition chemical potential \(\mu_\ast = \lambda h_{\mathrm{tr}}\), completing the proof of Theorem~\ref{thm:direct}.

\section{Discussion}\label{sec:discussion}

\subsection{Finite-dimensional fluctuations versus mean-field behavior}\label{subsec:disc-mf}

Because the unit cell of \(G_{d, m, L}\) is a large complete bipartite graph \(K_{m,m}\), it is important to clarify precisely what the finite decoration does and does not do. In conventional mean-field models that suppress long-wavelength phase fluctuations, continuous symmetry breaking occurs even in two dimensions at positive temperature. In Theorem~\ref{thm:direct}, by contrast, \(m\) is held strictly finite before taking \(L \to \infty\), the graph has fixed finite degree \(m + 2d\) and nearest-neighbor range in cell coordinates, and every long-distance observable exhibits true \(d\)-dimensional statistical mechanics.

This distinction is visible directly inside Theorem~\ref{thm:direct}:
\begin{itemize}
  \item In three dimensions, bare electronic pairs condense eventually in \(L\) with macroscopic ODLRO (\(G_{xy} \ge B/2\), sitewise \(M_{ij} \ge B/4\) for \(r \ge r_0\) at sufficiently large \(r_0\), eigenvalue \(\ge V B / 4\)) and extensive static susceptibility (\(\chi_L \ge \beta V B / 8\)).
  \item In two dimensions at the very same finite \(m\), the pair matrix obeys the all-volume operator bound \(0 \le M \le 32 V \ee^\nu (1 + L)^{-\nu} \mathbf{1}\) uniformly across all chemical potentials \(\mu \in \R\) and all \(L \ge 3\), forcing the condensate fraction in every spatial mode to vanish uniformly as \(L \to \infty\); meanwhile, on \((h_{\mathrm{tr}}, \bar{h}]\), bare pair correlations eventually obey two-sided algebraic bounds and the static susceptibility diverges only subextensively (\(\chi_L \to \infty\) while \(\chi_L / (\beta V) \to 0\) uniformly in \(\mu\)), with both winding and transverse stiffnesses bounded below by \(\lambda/6\) eventually in \(L\).
\end{itemize}
Thus the large finite cell provides a local energy separation between the axial checkerboard states and the transverse pairing state with a controlled intercell bond deficit \(P_{CS} \ge 2 K_0\), while all infrared physics is controlled by the genuine two- or three-dimensional Euclidean torus.

Contrasting this mechanism with prior rigorous work highlights two structural differences. Whereas Miyao's low-temperature CDW proofs for extended electron--phonon models~\cite{miyao2016,miyao2024} rely on a bare intersite repulsion \(V_{\mathrm{nn}} > 0\), here \(V_{\mathrm{nn}} = 0\): virtual hopping dynamically generates the diagonal coupling \(C_+ t^2 Z_i Z_{i'}\), which retardation makes strictly stronger than transverse pair transfer~\eqref{eq:virtual-amplitudes}. Unlike discrete quantum Pirogov--Sinai theory~\cite{dff1996,dff1999}, our interface analysis keeps angular integrations free across phase boundaries and controls the continuous \(U(1)\) pairing fluctuations via the positive Gaussian cosine representation and multiscale defect-sign summation.

Moreover,~\eqref{eq:effective-spin} connects directly to two numerical threads. With \((1 + Z_i)/2\) as a hard-core boson occupation number,~\eqref{eq:effective-spin} maps to hard-core bosons with nearest-neighbor repulsion, where square-lattice quantum Monte Carlo simulations by Schmid et al.~\cite{schmid2002} at repulsion three times the hopping amplitude found a first-order checkerboard-solid to superfluid transition with a density jump at low positive temperature. Likewise, the phase separation reported upon doping the square-lattice Hubbard--Holstein CDW insulator in variational Monte Carlo studies~\cite{ohgoe2017,karakuzu2017} reflects the equivalence between canonical density coexistence and a grand-canonical first-order jump: here \(n_L^{-1}(n) \to \mu_\ast\) uniformly on compact subintervals of \((a, b)\), while a homogeneous supersolid would require both checkerboard order and positive pair stiffness, which Theorem~\ref{thm:direct} excludes on either side of \(\mu_\ast\) throughout \([0, \lambda\bar{h}]\).

\subsection{Open problems}\label{subsec:disc-open}

Several sharp mathematical questions remain open beyond Theorem~\ref{thm:direct}:
\begin{enumerate}
  \item \emph{Smaller unit cells.} Theorem~\ref{thm:direct} is an asymptotic existence theorem for sufficiently large finite unit cells \(m\), large \(c\), and small \(t > 0\), without practical numerical thresholds. At half filling, finite-size scaling studies have estimated the CDW transition temperature for the square-lattice Hubbard--Holstein model~\cite{weber2018} and the simple cubic Holstein model (\(U = 0\))~\cite{cohenstead2020}. Whether a direct first-order CDW-to-pairing transition occurs on the minimal decorated lattice \(m = 1\) (two electronic sites per cell, degree \(1 + 2d\)) or on the undecorated one-site square or simple cubic lattice (one site per cell, degree \(2d\)) at \(U = g = \omega = 1\) remains open.
  \item \emph{Coexistence at the transition.} Theorem~\ref{thm:direct} establishes a pressure corner at the unique phase-separating point \(\mu_\ast = \lambda h_{\mathrm{tr}}\) in \([0, \lambda\bar{h}]\) and precludes continuous density passage across \((a, b)\), while leaving open the complete classification of infinite-volume Gibbs states and phase mixing ratios at \(\mu = \mu_\ast\), as well as differentiability of \(P(\mu)\) at fields \(\mu \ne \pm\mu_\ast\).
  \item \emph{Two-dimensional critical properties.} In \(d = 2\), our bounds establish algebraic pair decay with exponent \(1/1024\) in the lower correlation bound and exponent \(\nu = (2 + 2048 \beta t m)^{-1}\) in the upper correlation bound, together with positive stiffness \(\ge \lambda/6\), without determining the sharp temperature-dependent critical exponent \(\eta(T)\), proving a universal Nelson--Kosterlitz stiffness jump~\cite{nelsonkosterlitz1977}, or establishing uniqueness of a temperature-driven BKT transition at fixed chemical potential above \(\mu_\ast\).
  \item \emph{Beyond the weak-hopping regime.} Extending direct-transition proofs away from the weak-hopping regime \(t \downarrow 0\) or across arbitrary finite \(\omega > 0\) and \(U / (g^2/\omega)\) ratios remains a major challenge for rigorous many-body theory.
\end{enumerate}

\appendix
\section{Formal Verification}\label{app:verification}

\subsection{Theorem concordance}\label{subsec:app-lean}

Every main theorem, formal definition, and verified proof stage summarized in Sections~\ref{sec:model}--\ref{sec:susceptibility} corresponds directly to formally verified declarations in Lean~4.36.0 using Mathlib~\cite{lean4,mathlib}, packaged in the standalone Apache-2.0 repository \url{https://github.com/takkyu2/holstein-euclidean-transition-lean} (commit \code{d859632}; Zenodo archive \url{https://doi.org/10.5281/zenodo.25768973}). The repository contains \(1{,}675\) Lean \code{module} files totaling \(107{,}437\) physical lines: an independent specification \code{Challenge.lean} (\(993\) lines, \(53{,}074\) bytes, importing \(10\) pinned Mathlib submodules and containing one intentional \code{sorry} slot on \code{HH.euclidean_transition}), a public proof entry point \code{Solution.lean} importing \code{Holstein.CertifyTori} (never importing \code{Challenge.lean}), \(1{,}671\) proof modules under \code{Holstein/}, the \(60\)-declaration axiom checkpoint file \code{Axioms.lean}, and the standalone corner-audit file \code{checks/corner.lean}. All \(1{,}672\) modules in the transitive import closure of \code{Solution.lean} contain zero \code{sorry} placeholders, zero \code{native_decide} calls, zero custom axioms, zero unreachable modules, and zero compiler warnings. The definition prefix of \code{Holstein/Specification.lean} matches \code{Challenge.lean} byte for byte. Table~\ref{tab:concordance} maps every theorem and section in this paper to the corresponding Lean declarations and modules (where \code{HH.J} denotes \(C_-\), \code{HH.Euclidean.scale m t} denotes \(\lambda = m C_- t^2\), and the internal Lean namespace \code{HH.Z8} houses the decorated periodic torus proofs).

\begin{table}[tbp]
\centering
\caption{Concordance between results in this paper and the standalone Lean~4.36.0 formalization \code{holstein-euclidean-transition-lean}. In \code{Challenge.lean}, Theorems~\ref{thm:foundations} and~\ref{thm:direct} are unified into the single comparison target \code{HH.euclidean_transition}; abbreviated specification names in rows~2--7 live inside the \code{HH.Euclidean} namespace.}
\label{tab:concordance}
\scriptsize
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Paper result / section & Specification in \code{Challenge.lean} & Primary proof modules (\code{Holstein/} and \code{Solution.lean}) \\
\midrule
Theorem~\ref{thm:foundations}(1) (oscillators, CAR, Fock Gibbs) & \code{Microscopic}, \code{LatticeCAR}, \code{Variational}, \code{WaveOrder}, \code{FarOrder}, \code{Heat.ThermalValidity}, \code{Heat.FiniteThermodynamics}, \code{Spectrum.CompleteGibbs} & \code{Fock01.lean}--\code{Fock09.lean}, \code{Rotate01.lean}--\code{Rotate02.lean}, \code{Uniform.lean} \\
Theorem~\ref{thm:foundations}(2) (tori, Peierls analyticity) & \code{Euclidean.Operators}, \code{Euclidean.Tori}, \code{Crystal}, \code{FluxLaw}, \code{WaveTest} & \code{Crystal.lean}, \code{Wires.lean}, \code{ZModel.lean}, \code{CertifyFlux.lean}, \code{CertifyTori.lean} \\
Section~\ref{sec:cell} (two-disk selection, crossing, penalties) & \code{Selected}, \code{Minimizes}, \code{costs}, \code{limitingJump}, \code{jumpError} & \code{UnitZ.lean}, \code{Radial.lean}, \code{Exclude.lean}, \code{ShiftZ.lean}, \code{CellSelection.lean}, \code{JumpError.lean} \\
Section~\ref{sec:corner} (angular trace, odd-period cuts, pressure corner) & \code{CornerAt}, \code{Corner}, \code{Gap}, \code{Rounding}, \code{Located}, \code{Doped} & \code{PeriodBody.lean}, \code{PeriodExact.lean}, \code{PortJoint.lean}, \code{SeamHeight.lean}, \code{SeamCodes.lean}, \code{FoldBound.lean}, \code{ShardMixed.lean}, \code{PrismAssemble.lean}, \code{Bulk.lean}, \code{CornerTheorem.lean}, \code{DensityPin.lean}, \code{VacDoped.lean}, \code{WideChart.lean} \\
Theorem~\ref{thm:direct}(2) and Section~\ref{sec:checkerboard} (CDW order, sitewise control, vanishing stiffness) & \code{Checkerboard}, \code{LeftOrder}, \code{ChargeAt}, \code{LatticeAt}, \code{ShortPair}, \code{Still}, \code{Tracked}, \code{PolarBound}, \code{LowWaves} & \code{WideOrder.lean}, \code{OscLadder.lean}, \code{OscClip.lean}, \code{LensPhysical.lean}, \code{LensSites.lean}, \code{WideWeak.lean}, \code{WardSecond.lean}, \code{PolarRates.lean} \\
Theorem~\ref{thm:direct}(3) and Section~\ref{sec:pairing} (stiffness, 3D ODLRO, 2D algebraic pairing, Mermin--Wagner) & \code{Coherent}, \code{ShortCharge}, \code{Flowing}, \code{HighWaves}, \code{LongPair}, \code{Extensive}, \code{Floor}, \code{PowerLaw}, \code{Census}, \code{UniformPlane} & \code{KeelCycle.lean}, \code{KeelOrder.lean}, \code{DirectThree.lean}, \code{DrumPlane.lean}, \code{DrumContract.lean}, \code{DrumPower.lean}, \code{DrumHigh.lean}, \code{DirectTwo.lean}, \code{PlaneLimit.lean}, \code{PlanarUpper.lean} \\
Theorem~\ref{thm:direct}(4)--(5) and Section~\ref{sec:susceptibility} (static susceptibility, uniqueness) & \code{TraceControl}, \code{BoundedPair}, \code{RisingPair}, \code{BulkStatic}, \code{Separating}, \code{UniqueBoundary} & \code{KuboLimit.lean}, \code{KuboChord.lean}, \code{KuboUniform.lean}, \code{PairMass.lean}, \code{PairCeiling.lean}, \code{PairSignal.lean}, \code{PairVolume.lean}, \code{PlaneScaling.lean}, \code{DirectBoundary.lean} \\
Unified 2D/3D target & \code{Euclidean.Direct}, \code{HH.euclidean_transition} & \code{DirectSites.lean}, \code{DirectComplete.lean}, \code{CertifyTori.lean}, \code{Solution.lean} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Dual-kernel verification}\label{subsec:app-verify}

On December~28, 2026 on an x86-64 Linux host (Python~3.12.3), a single clean verification pass (\code{VERIFY_JOBS=3 scripts/verify.sh}, one thread per Lean worker) compiled the isolated \code{Challenge.lean} module, all \(1{,}672\) proof-closure modules, \code{Axioms.lean}, \code{checks/corner.lean}, and the generated full-inventory \code{Audit.lean} into a fresh directory with zero warnings on all proof modules, audited \texttt{\#print axioms} on all \(9{,}286\) named public declarations in the proof closure (including \(6{,}626\) \code{theorem} declarations, confirming that \code{HH.euclidean_transition} depends exclusively on \code{propext}, \code{Classical.choice}, and \code{Quot.sound}), and immediately executed \code{scripts/compare.sh} inside \code{bubblewrap}. Both \code{con-ron --jobs=2 --verified} (accepting \(67{,}647\) exported declarations) and Lean's default kernel independently accepted the identical exported \code{Solution} artifact, terminating with \code{Your solution is okay!}. An independent structural audit (\code{checks/export_audit.py}) further verified that the target type and all \(305\) reachable auxiliary \code{HH} declarations match across \(15{,}028\) expression pairs in the exported NDJSON artifacts, with \code{sorryAx} confined solely to the challenge proof slot.

Subsequent standalone packaging removed internal draft manuscript outputs and development notes, performed strictly comment-only cleanups across fourteen Lean files (leaving \(100\%\) of non-comment Lean code and exact physical line counts byte-for-byte identical across all \(1{,}675\) Lean files, attested by the invariant code-only SHA-256 digest in Table~\ref{tab:verify}), and added English documentation, Palomar v0.4 metadata, and offline static contract checking (\code{scripts/check.py --manifest}). Table~\ref{tab:verify} summarizes the recorded metrics and SHA-256 digests.

\begin{table}[tbp]
\centering
\caption{Verification metrics and SHA-256 fingerprints for the companion Lean~4.36.0 repository.}
\label{tab:verify}
\scriptsize
\renewcommand{\arraystretch}{1.00}
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Recorded value \\
\midrule
Lean toolchain & \code{leanprover/lean4:v4.36.0} (\code{611c117bfaf7b7ae...}) \\
Mathlib pin & \code{v4.36.0} (\code{fc4f59e577feb1a4...}, \(9\) pinned packages, \(36\) direct imports) \\
Standalone checkout size & \(1{,}777\) files, \(5{,}221{,}582\) bytes (\(4.98\) MiB; limit \(500\) MiB) \\
Lean source inventory & \(1{,}675\) \code{module} files, \(107{,}437\) lines; \code{Challenge.lean} \(993\) lines / \(53{,}074\) B \\
Build + 9,286-decl.\ audit & \(1{,}448.83\) s wall, max process RSS \(2.00\) GiB, exit \(0\) \\
Export + dual-kernel check & \(243.99\) s wall (\code{con-ron} + Lean default: \(193.01\) s, \(67{,}647\) decls), exit \(0\) \\
Total single-pass time & \(1{,}697.51\) s, max process RSS \(3.90\) GiB (sampled tree peak \(5.56\) GiB) \\
Code-only Lean SHA-256 & \code{fecd1d61c7ca5041010c69c345dda510eedacc7c7b06bdeeb4e4661d278e0f3c} \\
Standalone \code{lean-sha256} & \code{f2a4c145209be7e121073592e31a4cba9e5e16422e47946a76565cdc2447a154} \\
Standalone \code{inputs-sha256} & \code{d1350cfd2cdb295ca953e32864a4044f86587acf0f24f0001be01e2e9343376e} \\
Pre-packaging VM inputs & \code{1336705f2193de6fba8b3b5b0905520405a266e9f745fc2d0c0db72856e039f9} \\
Apache-2.0 \code{LICENSE} & \code{cfc7749b96f63bd31c3c42b5c471bf756814053e847c10f3eb003417bc523d30} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Independent finite-volume checks}\label{subsec:app-checks}

Thirty-four deterministic Python diagnostic scripts in \code{checks/} (completely separate from Lean and supplying no premise to the proof) independently verify finite-volume identities, sign conventions, and numerical normalizations; highlights include:
{\small\begin{itemize}\setlength{\itemsep}{1.5pt}\setlength{\parskip}{0pt}
  \item \code{checks/cell.py} and \code{checks/spin_count.py}: verify the two-disk variational branches, crossing \(H\), slopes, and bond penalties at \(c \in \{32, 128, 1024, 10^6\}\) using 128-decimal-digit working arithmetic, and match total-spin multiplet reductions against dense \(K_{m,m}\) matrices through \(m = 5\) while continuing reduced multiplet checks through \(m = 48\).
  \item \code{checks/port.py} and \code{checks/period.py}: confirm matched-label two-cell contractions to \(< 6.3 \times 10^{-16}\) (exposing \(O(0.5)\) errors from independent endpoint averaging at third order) and check the exact \(2N\)-angle trace identity on three cells to relative error \(< 2.5 \times 10^{-14}\).
  \item \code{checks/seam.py}: exhaustively scans the oblique height \(n_s(x)\) in 2D and 3D over side lengths \(L \in \{600,\allowbreak 601,\allowbreak 602,\allowbreak 603,\allowbreak 997,\allowbreak 1024,\allowbreak 10001\}\), confirming same-parity tree components of maximum size \(4\) (2D) and \(8\) (3D) while naive coordinate parity leaves a same-parity square at \(L = 601\).
  \item \code{checks/kubo.py} and \code{checks/pair_block.py}: test the bare-pair Kubo susceptibility on finite oscillator sections of a two-site cell through \(K = 5\) using the unrestricted intermediate pair overlap (Fr\'echet derivative versus spectral logarithmic mean agreeing to \(< 3.4 \times 10^{-16}\), while truncating the intermediate oscillator sum between annihilators causes a \(4.03 \times 10^{-4}\) error), and match two-electron vacuum-to-pair block traces in occupation and momentum bases across \(16\) torus parameter sets to \(< 1.82 \times 10^{-15}\).
  \item \code{checks/plane.py}: verifies 2D Gaussian winding sums against the dual Poisson representation to \(< 2.8 \times 10^{-15}\) (demonstrating at \(k = 0.125\) across \(L \in \{16, 64, 256, 1024\}\) that dropping nonzero windings overestimates antipodal correlations by \(\approx 98.4\%\)) and confirms exact zero change from auxiliary bonds on all \(3{,}852\) disconnected pairs of a four-angle enumeration varying five free sites on the \(8 \times 8\) torus.
\end{itemize}}

\end{document}